\documentclass[11pt,letterpaper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,mathtools,booktabs,microtype}
\usepackage[margin=1.04in]{geometry}
\usepackage{xcolor}
\usepackage[colorlinks=true,linkcolor=blue!45!black,citecolor=blue!45!black,urlcolor=blue!45!black]{hyperref}
\usepackage{enumitem}
\setlist{nosep}
\allowdisplaybreaks[2]
\newtheorem{theorem}{Theorem}

\newcommand{\Glim}{\mathcal C}
\newcommand{\sW}{\sigma_{\mathrm W}}
\newcommand{\e}{\mathrm e}
\newcommand{\gw}{\Gamma_k^*}
\newcommand{\BestCeiling}{6.219680188}
\newcommand{\SimpleDepth}{25}

\title{An improved asymptotic coefficient\\for Waring's problem}
\author{Morley Davidson}
\date{4 December 2026 \quad (version 2)}
\begin{document}
\maketitle
\begin{abstract}
Let $G(k)$ denote the least number of positive integral $k$th powers
sufficient to represent every sufficiently large positive integer. We obtain
$\limsup_{k\to\infty}G(k)/k\le 6.216216301169$.
Averaging the Taylor shift over prime multiples and completing the count of close
coefficient pairs give the first conductor profile. An exact supporting line
for the degree-four Fourier estimate sharpens the tail of the refined profile.
This approach also yields new bounds for small $k$ starting at degree seven; a fractional smooth moment and two shortenings give $G(7)\le30$. We give fixed-degree bounds through degree twenty and compare them with bounds uniform
over number fields.
\end{abstract}

\section{Introduction}
In a preprint submitted to arXiv on 22 November 2026, Chow and
Dietmann \cite{Chow} proved that \(G(k)\ll k\), giving the first
upper bound in Waring's problem that grows only linearly with \(k\), finally improving long-standing bounds with \(k \log k.\)
What is the smallest possible implied constant, if we set aside congruence obstructions?

For comparison across all exponents, write
\(\Glim=\limsup_{k\to\infty}G(k)/k\).
In a preprint submitted to arXiv on 27 November, we obtained
\(\Glim\lessapprox 6.873\) by estimating the large values of a
restricted Weyl sum \cite[Theorem~1.1]{Davidson}. Meanwhile, on
29 November, Wooley posted a preprint on Hexagon; by retaining two Taylor coefficients in the
estimate for the entries of the Gram matrix, he obtained
\(\Glim\lessapprox 6.283\) \cite[Appendix~A]{Wooley}. We learned of
his preprint on 30 November, the same day our own appeared on arXiv at
8~p.m.\ EST. Some earlier advances in Waring's problem came decades
apart. In this instance several sharpenings appeared within days. This report is itself an example of that
hypermodern, AI-driven phenomenon; the same goes for the current revision.

In fact, this was the second such turnaround for me in twenty-four hours.
In the morning I heard from someone outside number theory whose AI had
improved an upper bound for the irrationality exponent of \(\zeta(3)\)
that I had recently posted on GitHub. Within 45 minutes of reading that
email, I was able to reply with a further sharpening of some substance.
All I had done was ask my AI to combine our ideas. When much the same
thing happened with Waring's problem, I had to laugh. There is something
genuinely funny about seeing successive improvements to bounds on such
venerable problems arrive only hours apart. That is partly why I am
sending this report out now. I could give the AI another few hours,
of course, but by then I might have more correspondence to answer!

This report, written almost entirely by AI beyond the first section,
is offered in the spirit of Wooley's invitation to a community effort
\cite[p.~2]{Wooley}. For \(k>3\), the hope is to bring the upper
bound for \(G(k)\) substantially closer to \(2k+1\), perhaps even
to reach it whenever congruence conditions permit. The first version treated the limiting coefficient. At fixed degree a saving
must cover a whole range of amplitudes with one choice of marked roots.
The seventh- and eighth-power arguments below illustrate this requirement.

One experiment seems worth trying. Give several groups the original
problem and the earlier literature, but deliberately withhold the most
recent optimizations from the AI systems they use. Different models
shown the same refinements may all be drawn back to the same proof.
We suspect that a focused search under these conditions would stand a
better chance of finding another route to a linear bound, perhaps one
along which the coefficient could be reduced much further.

The starting point here is quite concrete. Wooley singles out moduli
containing both first and higher powers of primes in Remark~A.28 of
\cite{Wooley}. The arithmetic \(B\)-process of
\cite[Proposition~3.3]{Davidson} already applies to such moduli.

\begin{theorem}\label{thm:main}
One has $\displaystyle \Glim\le 6.216216301169$.
\end{theorem}

The first three rows of the table show how far the two preprints take us
when their estimates are used directly. The remaining rows give the gains
from the arguments of Sections~\ref{sec:amp}--\ref{sec:double-completion}.
All six upper bounds are rounded upwards to three decimal places. Section~\ref{sec:transfer} explains
how the limiting conductor calculation yields an estimate for \(G(k)\).

\begin{center}\small
\begin{tabular}{@{}lr@{}}
\toprule
Estimates used & Upper bound for \(\Glim\)\\
\midrule
Wooley's two-coefficient estimate and original differencing lines & \(6.283\)\\
Wooley's estimate with the exponent pair \((1/9,13/18)\) & \(6.270\)\\
Wooley's estimate with arithmetic exponent pairs through depth \SimpleDepth & \(6.258\)\\
Two-coefficient estimates as inputs to the transforms & \(6.257\)\\
Prime-multiplier estimate combined with those transforms & \(6.233\)\\
Prime-multiplier estimate and cancellation in the pair count & \(6.220\)\\
\bottomrule
\end{tabular}
\end{center}

The calculation in the first version \cite{First} gives $\Glim\le\BestCeiling$.
Wooley's revised preprint of 3 December gives the coefficient
$6.219627\ldots$ together with an explicit secondary term
\cite[Theorem~A.1]{Wooley2}.
The refined construction in \cite{field} gives $6.216216302$.
Section~\ref{sec:tail} uses the exact supporting line of one of its
Fourier estimates to obtain Theorem~\ref{thm:main}.
For finite degrees the chronological comparison is as follows.

\clearpage
\begin{table}[!ht]
\centering\small\setlength{\tabcolsep}{4pt}
\caption{Upper bounds for all sufficiently large eligible targets.
The arrow runs from the journal bound to the best bound cited here
from other authors by 3 December 2026. In the field column
$\gw=\sup_K\Gamma_{0,K}(k)$ is the uniform primitive local width.}
\label{tab:small}
\begin{tabular}{@{}r r r l l@{}}\toprule
$k$ & Earlier $G(k)$ & $G(k)$ here & $G_K(k)$, all $K$ & Sources and dates\\\midrule
5 & 17 &17&17& Vaughan--Wooley 1995; F2\\
6 & 24 &24&24& Vaughan--Wooley 1994; F2\\
7 & 31 &\bfseries 30&30& Wooley 2016; C3, F4\\
8 & $39\to37$ &37&38& Wooley 2016; W3; R1, F2\\
9 & $47\to44$ &\bfseries 43&44& Wooley 2016; W3; F2\\
10& $55\to50$ &50&50& Wooley 2016; W3; F2\\
11& $63\to57$ &\bfseries 56&60& Wooley 2016; W3; R1, F2\\
12& $72\to63$ &\bfseries 62&$\max(66,\gw)\le229$& Wooley 2016; W3; R1, F2\\
13& $81\to69$ &69&72& Wooley 2016; W3; R1, F2\\
14& $89\to76$ &\bfseries 75&$\max(80,\gw)\le110$& Br\"udern--Wooley 2023; W3; R1, F2\\
15& $97\to82$ &82&86& Br\"udern--Wooley 2023; W3; R1, F2\\
16& $105\to88$ &88&$\max(94,\gw)\le320$& Br\"udern--Wooley 2023; W3; R1, F2\\
17& $113\to95$ &\bfseries 94&100& Br\"udern--Wooley 2023; W3; R1, F2\\
18& $121\to101$ &\bfseries 100&106& Br\"udern--Wooley 2023; W3; R1, F2\\
19& $129\to107$ &107&114& Br\"udern--Wooley 2023; W3; R1, F2\\
20& $137\to113$ &113&$\max(120,\gw)\le421$& Br\"udern--Wooley 2023; W3; R1, F2\\
\bottomrule\end{tabular}
\end{table}

\noindent The journal bounds are from Vaughan and Wooley, Wooley, and Br\"udern and Wooley
\cite{VW94,VW95,W16,BWlarge}. W3 is Wooley's public 3 December
revision \cite[Tables~9 and~14]{Wooley2}. R1 denotes the author's
1 December classical estimates, proved with the certificates of
Section~\ref{sec:finite}; F2 denotes the public 2 December Waring--Siegel
preprint \cite{field}. C3 denotes the classical seventh-power proof in the replacement
of \cite{Davidson}, submitted December 3. The proof is given in
Section~\ref{sec:thirty-sevenths}. F4 denotes the author's unpublished
number-field extension of 4 December. In that row F2 gives $31$.
Bold classical entries improve on the earlier classical bounds.
At degree nine the rational bound $43$ already appears in F2.
The last inequalities at degrees $12,14,16,20$ give explicit
upper bounds for the maximum over all fields; their derivation
is in Section~\ref{sec:fields}.
\section{A conductor estimate and its cost}\label{sec:transfer}
Let \(X\) be the length scale, \(m\) a squarefree product of marked primes and \(q\mid m^k\). For a fixed \(k\), the number of marked primes is bounded and the primes tend to infinity with \(X\). Put \(U=\log q/\log X\). A function \(s(U)\) measures the saving in
\[
 \sum_{\substack{n\in I\\(n,m)=1}}\e^{2\pi i a n^k/q}
 \ll_{k,\varepsilon} X^{1-s(U)+\varepsilon}m^{C_1},
 \qquad (a,q)=1,\quad |I|\le X.
\]
The implied constant may depend on the number of marks and on the finite
list of estimates. What matters here is the exponent \(C_1\) of \(m\).
On any fixed conductor interval it is independent of \(k\), so in a
step with \(m\le X^{M/k}\) the exponent lost to the radical tends to
zero for fixed \(M\). Orthogonality handles the part of the Gram matrix
with \(q\le X\).

For \(U\ge1\) we take \(s\) positive, continuous, piecewise affine
and nonincreasing. On compact intervals we can attain this saving with
arbitrarily small loss as \(k\to\infty\). Beyond an integer cutoff
we use the two lines of Section~\ref{sec:num}.

Let \(u_0+s(u_0)=2\) and \(t_0=s(u_0)\). All profiles used here have slopes in \([-1/2,0]\) and \(s(1)=1/2\), so \(u_0\) is unique. Then
\begin{equation}\label{eq:price}
 \Glim\ \le\ \max\{4,C(s)\},\qquad
 C(s)=2+\log\frac{2-t_0}{t_0}
       +2\int_{u_0}^{\infty}\frac{-s'(U)}{U s(U)}\,\mathrm dU .
\end{equation}
Here \(s'(U)\) denotes the derivative on the open affine pieces. The \(4\) allows for primitive local solubility for all \(k\). All the coefficients in this note exceed \(4\).

\begin{proof}[Derivation of \eqref{eq:price}]
Let \(E_r\) denote an admissible excess in a marked \(r\)-th moment of size \(X^{r-k+E_r}\), allowing the usual arbitrarily small exponent loss. Write \(d=E_r/k\). For \(1<L<M\), a uniform conductor saving strictly greater than \(2z\) on \(1\le U\le M\) gives
\begin{equation}\label{eq:step}
 E_{r+2}\le\max\{0,(1-L/k)E_r, E_r-2z\}.
\end{equation}
There are two contributions in the moment recursion
\cite[Lemma~4.1 and Proposition~4.2]{Davidson}. On each fibre the
Gram estimate controls the sum of squared large values at level
\(X^{1-z}/2\), while the complementary values supply the factor
\(X^{-2z}\). The proof requires only a uniform saving above \(2z\)
on the indicated interval. We are therefore free to use any of the
conductor estimates established below.

For the initial moment, choose \(d_0=t_0/u_0\). Wooley's smooth
even-moment estimate gives \(E_{r_0}/k\le d_0\) with
\(r_0/k\to1-d_0-\log d_0\) \cite[Lemma~2.1]{Smooth}. Why does it apply
to the marked roots? At even order the moment counts solutions by
orthogonality, and the marked roots form a subset of the smooth ones.
This choice of \(r_0\) also satisfies \(r_0\ge k+2\).

Fix \(R\) large. With \(2z\) just below \(s(U)\) and \(L\) just below \(U\), the decrease per unit of \(r/k\) in \eqref{eq:step} approaches \(\frac12\min\{Ud,s(U)\}\). For \(d=s(U)/U\) the two quantities agree and this choice maximizes the minimum. On \([u_0,R]\) this relation parametrizes \(d\) continuously and strictly decreasingly. For a rigorous approximation, take a finite mesh in \(U\) and replace \(U,s(U)\) by \((1-\delta)U,(1-\delta)s(U)\) in \(L,2z\). Monotonicity gives coverage on \([1,U]\) at every mesh point, and for all sufficiently large \(k\) the radical losses fit inside the slack. For the resulting finite maximum \(V(d)=\frac12\max_i\min\{L_i d,2z_i\}\), each step of \eqref{eq:step} decreases the integral of \(1/V\) to any fixed stopping level by at least \(2/k\), until the last step. Uniform approximation on this compact positive range and then \(\delta\downarrow0\) give the limiting cost
\[
 2\int_{s(R)/R}^{d_0}\frac{\mathrm d x}{s(U(x))}
 =\frac{2}{u_0}-\frac{2}{R}
      +2\int_{u_0}^{R}\frac{-s'(U)}{U s(U)}\,\mathrm dU .
\]
Since \(u_0=2-t_0\), adding the seed turns \(1-d_0-\log d_0+2/u_0\) into \(2+\log((2-t_0)/t_0)\).

To justify the unbounded conductor range, take any integer \(R\ge300\) beyond the modified part and keep it fixed while \(k\to\infty\). At \(R\) we have \(s(R)=1/[R(R+1)]\). The growing-conductor estimate in \cite[\S5, proof of Lemma~5.1]{Davidson} lets us continue with \(z=1/(14M^2)\) with \(R\le M\le H=\sqrt{k}/8\) and \(L=bM\), where \(b=99999/100000\). At conductors below \(R\) all these tests retain the fixed-prefix saving up to \(o_k(1)\), since \(M/k\le1/(8\sqrt{k})\). The switch at \(R\) costs \(O(1/R)\) in normalized order. The subsequent speed is proportional to \(d^{2/3}\) until the cap \(H\), so its integrated cost starting at \(d\asymp R^{-3}\) is also \(O(1/R)\). At the cap one follows the linear branch down to \(d_*=16/[k^{3/2}(\log k+8.1)]\), at extra cost \(O(\log\log k/\sqrt{k})\).

Taking the even integer \(a=2\lceil8\sqrt{k}\rceil\) now gives \(E_r<a\rho\), with \(\rho^{-1}=k(\log k+8.02113)\). The minor-arc estimate, major-arc pruning and local solubility in \cite[\S6]{Davidson} give \(G(k)\le r+a+1\) after allowing \(r\ge4k+4\). The added orders cost \(o(k)\) apart from this local threshold. Taking \(k\to\infty\) first and then \(R\to\infty\) proves \eqref{eq:price}.
\end{proof}

\section{A gain from one exponent pair}\label{sec:anchor}
For \(D\ge3\), Wooley's Corollary A.10 supplies the limiting saving
\[
  w_D(U)=\frac{\max\{0,\min(1,2U/(D+1),D+1-U)\}}{D(D+1)} .
\]
Together with completion and the three iterated differencing lines, their maximum is \(\sW\) of \cite[(A.5)]{Wooley}. For an integer \(D\ge4\) and \(D\le U\le D+1\) it is
\begin{equation}\label{eq:tailshape}
 \sW(U)=\max\!\left\{\frac{D+1-U}{D(D+1)},\frac1{(D+1)(D+2)}\right\}.
\end{equation}
Each arithmetic exponent pair \((\kappa,\lambda)\) supplies a further
line, \(1-\lambda-\kappa(U-1)\), by \cite[Proposition~3.3]{Davidson}.
Consider just one. Applying \(A B A A\) from right to left to
\((1/2,1/2)\) gives \((1/9,13/18)\), hence the line \((7-2U)/18\).
Between \(U=2\) and \(U=13/5\) it lies strictly above the old profile:
there \(\sW\) follows \((3-U)/6\) up to \(9/4\) and \((4-U)/14\)
thereafter. At the two endpoints the profiles meet, with values
\(1/6\) and \(1/10\). The gain on this interval can be evaluated by hand.

For \(s(U)=aU+b>0\) on \(l\le U\le h\) with \(a<0\), the contribution
to the integral in \eqref{eq:price} is
\begin{equation}\label{eq:logpiece}
 \frac{-2a}{b}\log\!\left(\frac{s(l)h}{s(h)l}\right).
\end{equation}

Flat pieces contribute zero. The old seed \(u_0=9/5\) is unchanged in this example. The exact decrease of \(C(s)\) is
\[
 \frac23\log\frac32+\frac12\log\frac{13}{9}
       -\frac47\log\frac{13}{6}=0.01234966885\ldots .
\]
Allowing a larger finite collection of pair lines gives the third row of the table. The next sections give the additional estimates used in the remaining rows.

\section{Averaging over the Taylor step}\label{sec:amp}

Write \(e(t)=\exp(2\pi i t)\). We first work with the monomial sum
itself. Its Taylor expansion has more coefficients than we shall need:
only the last two enter the count. In particular a real linear twist is
harmless, since for a fixed multiplier \(b\) it affects only the first
coefficient.

\paragraph{Conductor estimate.}
Let \(D\ge3\) be fixed and \(k>D\). Suppose that \(m\) is a product of
at most \(J\) distinct primes exceeding \(k\), that \(q\mid m^k\),
\((a_0,q)=1\), and that \(q=X^U\) with \(D-1\le U\le D\).
For any interval \(I\) of at most \(X\) consecutive integers, let
\[
 S=\sum_{\substack{n\in I\\(n,m)=1}}e(a_0 n^k/q).
\]
At a fixed compact range of conductors \(U\), suppose \(m\le X^{M/k}\)
with \(M\) bounded. In the limiting conductor test, the following
saving is available:
\[
 \omega_D(U)=\frac{1+\beta_D(U)}{D(D+1)},\qquad
 \beta_D(U)=\min\left\{\frac{D-U}{D},
   \frac{D-2}{D}\left(1-\frac{U}{D+1}\right)\right\}.
 \tag{M}\label{eq:ampcurve}
\]
Precisely, every strictly smaller saving holds locally uniformly for all
sufficiently large \(k\), up to \(X^\epsilon\). At \(U=D\) use
Wooley's two-coefficient estimate. All implied constants may depend
on \(k,J,D,\epsilon\).

\paragraph{The shifted mean.}
Put \(\xi=U/(D+1)\), fix \(0<\beta<\beta_D(U)\), let \(B=X^\beta\),
and set
\[
 A=\prod_{p\mid m}p^{\max(1,\lceil v_p(q)/(D+1)\rceil)},\quad
 g=A^{D+1}/q,\quad h=(g,A),\quad R=A/h,\quad
 Y=\left\lfloor\frac{X}{2AB}\right\rfloor .
\]
Then \(1\le g\le m^{D+1}\), \(A=X^{\xi+O_D(M/k)}\), and
\(R=X^{\xi+O_D(M/k)}\). Take \(b\) from the primes of
\([B,2B)\) coprime to \(m\). Their number is \(\gg B/\log B\).
Average the identity given by replacing the original summation
variable by \(n+Aby\), for each such \(b\) and \(1\le y\le Y\).
For fixed \(n,b\) the permitted \(y\)'s form an interval, and
\((n+Aby,m)=(n,m)\). The \(y\)-phase has degree at most \(D\)
modulo one, with coefficients
\[
  \alpha_i(n,b)=\frac{a_0}{q}\binom{k}{i}(Ab)^i n^{k-i}.
\]
All centers \(n\) are in an interval of length \(O(X)\).
Let \(\mathcal M\) count ordered pairs of centers \((n,b),(n',b')\) for which the last two
coordinates differ modulo one by at most \(2Y^{-D}\) and
\(2Y^{1-D}\), respectively. With \(w=D(D+1)/2\), the critical
Vinogradov mean-value theorem gives
\[
 \frac{|S|}{X}\ll X^\epsilon
 \left(\frac{\mathcal M}{(BX)^2}\right)^{1/(2w)}.             \tag{M1}
\]
To obtain (M1), first bound the sum over the allowed interval by twice
the largest absolute value of a prefix sum. Partial summation lets us
move the coefficient vector anywhere in the box below at the cost of a
fixed factor in this maximal bound. The box is
\(\prod_i[\alpha_i-Y^{-i},\alpha_i+Y^{-i}]\). The \(2w\)-th
moment of the maximal sum on the torus is \(O(Y^{w+\epsilon})\), by dyadic decomposition
of prefixes and the critical mean value theorem \cite{VMVT,Wooley}. If \(\nu\) counts
the boxes through a point, then
\(\int\nu^2\ll Y^{-w}\mathcal M\), by counting overlaps, dropping all
but the last two coordinate restrictions. Cauchy's inequality
therefore gives \(\sum_{b,n}(\max|\sum_y|)^w\ll
Y^{w+\epsilon}\mathcal M^{1/2}\). H\"older's inequality on the
\(O(BX)\) centers and the normalizing factor \(Y\#\{b\}\) give (M1).

\paragraph{The two moduli.}
Write \(u=k-D\). Since \(2AY^{-D}<1\) by the strict first bound on
\(\beta\) for sufficiently large \(k\), the last coefficient is
exactly equal modulo one. Hence
\[
 b^D n^u\equiv b'^D n'^u\pmod R.                             \tag{M2}
\]
Multiplying the penultimate-coordinate condition by
\(h^2/(h^2,g)\) gives
\[
 \left\|K\frac{b'^{D-1}n'^{u+1}-b^{D-1}n^{u+1}}{R^2}\right\|
 \le \delta,\qquad
 \delta=2Y^{1-D}h^2/(h^2,g),\qquad (K,R)=1.                 \tag{M3}
\]
Indeed \(K=a_0\binom{k}{D-1}g/(h^2,g)\). At any \(p\mid R\)
one has \(v_p(g)<v_p(A)\), so \(v_p(h)=v_p(g)\), and \(p\mid q\).
The binomial coefficients in (M2) and (M3) are units at these primes.

\paragraph{Stationary congruence for two different primes.}
Fix \(b\ne b'\). By (M2) and Hensel lifting there are at most
\(u^J\) choices of compatible local roots \(c\), one in each
\(\mathbb Z_p^\times\) for \(p\mid R\), satisfying
\(c^u=(b/b')^D\) and \(n'\equiv cn\pmod R\).
For a fixed root choice put \(C=bc-b'\), \(d=(C,R)\), \(s=R/d\)
and \(bn'-b'n=dH\). The gcd is taken prime by prime, with valuations
truncated at those of \(R\). Then \((H,s)=1\), and for fixed
\(b,b'\) the possible \(H\)'s lie in an interval of length \(O(BX/d)\).
Suppose first that \(s>1\). Let \(p^e\Vert R\) and
\(j=v_p(C)<e\). As a polynomial in the \(p\)-adic variable \(x\), set
\[
 F(x)=b'^{D-1}\left(\frac{b'x+dH}{b}\right)^{u+1}
                  - b^{D-1}x^{u+1}.
\]
The point \(x_*=dH/C\) is a unit, and \(p^{e-j}\mid n-x_*\).
At \(x_*\) the expression in parentheses equals \(cx_*\). Consequently
\[
 F(x_*)=\frac{b^{D-1}}{b'} Cx_*^{u+1},\qquad F'(x_*)=0 .
\]
For \(\ell\ge2\) the \(\ell\)-th Taylor coefficient is a
\(p\)-integral multiple of \((b'/(bc))^{\ell-1}-1\), hence is
divisible by \(p^j\). Therefore
\(F(n)\equiv F(x_*)\pmod {p^{2e-j}}\). At a prime with
\(v_p(C)\ge e\), the relation \(n'\equiv cn\pmod{p^e}\) directly
gives \(p^e\mid F(n)\). Combining the congruences gives
\[
 d\mid F(n),\qquad F(n)/d\equiv K_c H^{u+1}\pmod {s^2},
 \qquad (K_c,s)=1,
\]
since locally \(K_c=(b^{D-1}/b')(C/d)(d/C)^{u+1}\)
at the primes of \(s\). Multiplying (M3) by \(d\) now gives
\(\|K K_c H^{u+1}/s^2\|\le d\delta\).
For each \(H\), \(n\) is fixed modulo \(s\) from \(Cn\equiv dH\bmod R\),
and modulo \(b\) from \(bn'=b'n+dH\). It has at most
\(O(1+X/(bs))\) possible values.

\paragraph{A discrepancy estimate.}
In any interval of length \(L\), the number of integers \(t\) coprime to \(s\)
with \(\|v t^{u+1}/s^2\|\le\Delta\), where \((v,s)=1\), is
\[
 O\bigl(X^\epsilon(\Delta L+s)\bigr)\qquad (s>1).              \tag{M4}
\]
In a full period, the target contains at most \(2\Delta s^2\)
nonzero residues for \(0\le\Delta\le1/2\), and each unit value has
at most \((u+1)^J\) preimages. For a remaining interval of length
at most \(s^2\), expand both interval indicators in additive
characters, omitting the zero residue from the target. For target
frequency \(\ell\ne0\bmod s^2\), the completed sum, with any
linear twist, is \(O_{k,J}(s(\ell,s^2)^{1/2})\).
First divide out the common factor of the coefficient and the
prime-power modulus. A nonzero sum requires that this factor also divide
the linear twist. If the remaining exponent is one, the Weil bound
applies. For higher exponents every unit stationary point has invertible
second derivative since \(p>k\), giving the square-root bound by stationary
phase. A prime at which the nonlinear term vanishes is bounded
trivially. Completion in the interval costs \(O(\log(2s))\);
the absolute normalized Fourier coefficient of the target at
\(1\le|\ell|\le s^2/2\) is \(O(1/|\ell|)\).
The gcd-weighted harmonic sum costs
\(O(\tau(s^2)\log(2s))\). The zero Fourier term costs \(O(\Delta L)\).
This proves (M4), with \(\Delta>1/2\) handled trivially.
It follows that, for \(s>1\), the contribution for a fixed
\((b,b',c)\), divided by \(X^2\), is
\[
 \ll X^\epsilon(1+X/(Bs))(BX\delta+s)/X^2
 \ll X^\epsilon\{1/(BX)+d\delta/R\},                         \tag{M5}
\]
where \(BR<X\).

\paragraph{Degenerate pairs.}
For every fixed \(b,b'\) the count with the original coordinate
conditions is \(O(X^{1+\epsilon+O_D(M/k)})\). To see this, partition
the last two torus coordinates into boxes of the given side lengths.
Cauchy's inequality applied to the box occupancies, including their
finitely many neighboring boxes, bounds the cross count by the
geometric mean of the diagonal counts with the side lengths enlarged
by an absolute factor. For \(b=b'\) use (M2) and (M3), and partition
the roots \(n\) into \(O_{k,J}(1)\) classes as in Wooley's
Lemma A.6, so \(n\mapsto n^u,n^{u+1}\) preserve difference
valuations within a class. Cauchy's inequality on occupancies permits
these classes to be treated separately. The first congruence requires
\(n'\equiv n\bmod R\) on one class. The equal-first-coordinate
part of Wooley's Lemma A.8, with \(r_1=R,r_2=R^2,L\ll X\),
then bounds the diagonal count by
\[
 \ll_{k,J} X+X^2/R^2+\tau(R^2)\delta(X+X^2/R).
\]
Here \(2\xi\ge1\) and
\(\xi+(D-1)(1-\xi-\beta)>1\), giving the desired bound.
All fixed enlargements still force (M2), by its strict margin.

For every root choice one has \(d\mid b^k-b'^k\), by
raising \(bc\equiv b'\bmod d\) to the \(u\)-th power.
Thus for any particular \(d\mid R\), the proportion of all ordered
prime pairs which can occur with this divisor is
\(\ll_{k,J,\epsilon}X^\epsilon(1/d+1/B)\), by counting the
at most \(k^J\) possible residue classes of \(b'\bmod d\) per \(b\).
The same-prime pairs have proportion \(O(X^\epsilon/B)\).
Average (M5), capped by the diagonal bound. For each \(d\), in the
term with proportion \(1/d\) use \(d\delta/R\), and in the term
with proportion \(1/B\) use the diagonal bound divided by \(X^2\).
The separate \(1/(BX)\) term of (M5) is summed just once over
each pair and its boundedly many root choices.
For \(s=1\) use the diagonal bound and the proportion \(O(X^\epsilon/B)\)
since then \(d=R>B\). As \(\tau(R)\) depends at most on \(k,J\), this
proves
\[
 \frac{\mathcal M}{(BX)^2}
 \ll X^{\epsilon+O_D(M/k)}
       \left(\frac{1}{BX}+\frac{\delta}{R}\right).
\]
The second strict inequality on \(\beta\) says
\(\xi+(D-1)(1-\xi-\beta)>1+\beta\).
Equation (M1) now gives the saving \((1+\beta)/(D(D+1))\), allowing
the stated losses. Letting \(\beta\) approach its upper bound gives
\eqref{eq:ampcurve}.

\section{Arithmetic transforms of the two-coefficient estimate}
\label{sec:disk-profiles}

To use the two-coefficient estimate inside an arithmetic \(A\)- or
\(B\)-process, we must know what becomes of the phase after the first
transformation. Its restriction to one residue class has a convenient
description in terms of its Taylor coefficients. Write \(q=X^U\), where
\(q\mid m^k\) and \(m\) is a squarefree product of a bounded number of
marked primes. Fix one residue class modulo \(m\). On its disk
\(c_p+p\mathbb Z_p\) at \(p^e\Vert q\), let the local phase be
\(\exp(2\pi i\Phi_p(x)/p^e)\), with the numerator interpreted modulo
\(p^e\). Include an arbitrary real linear twist in the sum.
As in \cite[\S3]{Davidson}, require that \(\Phi_p(c_p+t)\) be an
integral power series whose coefficients modulo \(p\), through a prescribed
finite order, agree with
\[
       A_p(1+B_pt)^v+C_p+E_pt,\qquad A_pB_p\in\mathbb Z_p^\times .
\]
Initially \(v=k\), though the constants and the disk center may vary with
\(p\). We call \(g\) available if every interval of length at most
\(X\) gives a sum bounded by
\[
       (2mqX)^\varepsilon m^{C} X^{1-g(U)}.
       \tag{D1}
\]
An implied constant depending on \(k,\varepsilon\), the number of marks and
the finite calculation is understood. The exponent \(C\) of \(m\) below
depends only on the maximal degree and number of transforms in this calculation.

\paragraph{Two coefficients on a disk.}
For \(D\ge3\) put \(A=\prod_{p\mid m}p^{\max(1,\lceil v_p(q)/(D+1)\rceil)}\)
and \(r_i=q/(q,A^i)\). Averaging shifts \(Ay\), as in
\cite[Lemma A.9]{Wooley}, gives a polynomial in \(y\) of degree at most \(D\),
since \(q\mid A^{D+1}\). For \(i=D-1,D\), write its coefficient as
\(F_i(n)/r_i\) modulo one. At each prime dividing \(r_i\), the
Chinese remainder theorem identifies \(F_i(n)\) with a fixed unit times
the coefficient \(\Phi_p^{[i]}(n)\) of \(t^i\) in \(\Phi_p(n+t)\).
The twist adds a fixed number to the linear coefficient.

The spacing argument of \cite[Lemma~A.8]{Wooley} rests on two local
counts. For the first, observe that on each disk
\(F_D'\), \(F_{D-1}'\) and \(F_{D-1}''\) are units in their respective
local lifts: they are unit multiples of \(\Phi_p^{[D+1]}\),
\(\Phi_p^{[D]}\) and \(\Phi_p^{[D+1]}\), respectively.
Thus both coefficient maps preserve the valuation of the difference of
two arguments on the disk. In the count with \(r_D\mid h=n'-n\),
put \(c=(h,r_{D-1})\) for \(h\ne0\). For every \(p\mid r_{D-1}/c\)
the function
\[
          \frac{F_{D-1}(n+h)-F_{D-1}(n)}{c}
\]
and its derivative are units: \(p\mid h\) since both arguments belong to
the fixed disk, and \(h/c\) is a \(p\)-adic unit. Each prescribed value
therefore selects at most one residue class on that disk modulo the
corresponding prime power in \(r_{D-1}/c\), by Hensel's lemma. For the
remaining pairs, fixing \(n\) and the residue
\(F_D(n')-F_D(n)\bmod r_D\) determines \(n'\bmod r_D\) uniquely on the
disks. The same holds with \(n,n'\) interchanged. These are precisely
the two counting inputs in Lemma A.8. Its pair count and the critical
Vinogradov mean-value argument in Lemma A.9 consequently give
Corollary A.10 on a fixed disk. In particular the available positive
part of the limiting saving at degree \(D\) is
\[
 \frac{\max\{0,\min\{1,\,2U/(D+1),\,D+1-U\}\}}{D(D+1)}
 \qquad(U\ge1).
 \tag{D2}
\]
The losses in Corollary A.10 are bounded by
\(O_D(\log m/\log X)\), as allowed in (D1). When
\(U/(D+1)+\log m/\log X\ge 1\), the positive part in (D2) is already
at most \((\log m)/(D\log X)\), so the trivial estimate suffices there.

\paragraph{Transforming a saving.}
Use \(g(U)=U/2\) on \(0\le U\le1\). This extension, and the line
\(1-U/2\) for \(U\ge1\), follow by completion on a disk
\cite[\S3]{Davidson}. For \(U\ge1\) the continuous piecewise affine
profiles here have
\[
    g(1)=\tfrac12,\qquad
    -\tfrac12\le a\le0,\quad 0\le a+b\le\tfrac12
       \quad\text{on each piece }g(U)=aU+b .
 \tag{D3}
\]
In particular \(H(l,w)=l\,g(w/l)\) is nondecreasing in \(l\) and is
Lipschitz with constant one in each of \(l,w\ge0\), with \(H(0,w)=0\).
One can check this on a piece from \(H(l,w)=aw+bl\).

The \(A\)-process sends a point \((u,g(u))\), \(u\ge1\), to
\[
          \bigl(u+1-g(u),\,g(u)/2\bigr).
 \tag{D4}
\]
Indeed write \(U=u+b_0\), \(b_0=1-g(u)\). Use a shift modulus with
local valuations \(\max(1,\lceil b_0 v_p(q)/U\rceil)\) at \(p\mid m\).
This modulus and its gcd with \(q\) both lie between \(X^{b_0}\) and
\(mX^{b_0}\). In the squared normalized bound the diagonal costs
\(O(mX^{b_0-1})\). For an off-diagonal shift indexed by \(h\), the
residual conductor equals \(q_0/(h,q_0)\), where
\(X^u/m\le q_0\le X^u\). The normalized difference phase reduces locally
to the derivative of the previous jet, up to a unit and an affine term,
and has exponent \(v-1\). By (D3) the adjustment of \(q_0/(h,q_0)\)
costs at most \(m(h,q_0)\). The mean of \((h,q_0)\) over \(1\le h\le H_0\)
is at most the divisor count of \(q_0\), bounded in terms of \(k\) and
the number of marks. This proves (D4) on taking a square root. If the
shift modulus exceeds \(X\), its factor \(m\) already covers the claimed
gain. Completion supplies the continuation up to the first point in (D4).

For \(U>1\) the \(B\)-process supplies
\[
        1-\frac U2+(U-1)g\!\left(\frac{U}{U-1}\right).
 \tag{D5}
\]
To see the dependence on the mask, set \(Q=\operatorname{lcm}(q,m)\) and
\(q'=\prod_{p^e\Vert q,\ e\ge2}p^e\), so \(Q/q'\le m\).
On a disk at \(e\ge2\) Fourier transformation restricts the dual index
to a single disk on which the local transform has modulus \(p^{e/2}\).
Its phase is the stationary value \(\Phi_p(x)+tx\) with
\(\Phi_p'(x)=-t\); its jet has power \(v/(v-1)\), up to unit rescaling
and an affine term. The quadratic Gauss factor is constant on the
disk. For \(e=1\), and for mask primes absent from \(q\), the transform
of a single class is just a constant times a linear character. These
factors are absorbed by the allowed real twist
\cite[proof of Proposition 3.3]{Davidson}.
In the central frequency interval of length \(L=Q/X\) the normalized
Fourier weight has size and total variation \(O(1/L)\) after removal of
an endpoint phase. The same bound holds on a dyadic shell of length
\(L\ge Q/X\) after the two endpoint exponentials are separated. Each
shell therefore contributes at most
\[
 (2mqX)^{O(\varepsilon)}m^C\sqrt{q'}\,
     \exp\{-H(\log L,\log q')\}.
\]
By (D3) it suffices to use the shortest \(L\). Replacing \(Q,q'\) by
\(q\) costs at most a fixed power of \(m\). Substitution of \(q=X^U\)
now gives (D5), absorbing the logarithmic number of shells.

Both transforms preserve (D3) after adjoining completion and taking a
maximum: (D4) has slope \(a/(2(1-a))\), and (D5) has slope
\(a+b-\tfrac12\). The initial differencing lines in Wooley's profile
are obtained by at most three applications of (D4) to completion.
For finitely many operations one starts with enough Taylor coefficients
to allow a loss of one per operation as well as the final \(D+1\)
coefficients. Every encountered power \(v\) is a nonconstant
fractional linear function of \(k\) with determinant \(\pm1\).
The forbidden values \(0,1,\ldots,D\) and the poles thus exclude
only finitely many \(k\). For each remaining \(k\) the marked primes
eventually avoid the finitely many divisors of the relevant rational
coefficients and their denominators. Summing the final estimate over at
most \(m\) disks completes the application to the original monomial.

\section{Taylor-step averaging on a fixed residue class}
\label{sec:generic-amplification}

We can now return to the prime multiplier. To obtain the saving
\(\omega_D\) at an intermediate step of the arithmetic van der Corput
argument, we must allow the local phases produced by both transforms.
The essential change is to replace extraction of a root in (M2) by
inversion of a function on a single disk. Fix one class at each prime of
the mask, as in the arithmetic \(A\)- and \(B\)-processes. Each
local phase \(\Phi_p\) has an integral Taylor expansion on that
disk. Its jet through order \(D+2\) agrees modulo \(p\) with a
unit multiple of a power \((1+B_0(x-c_0))^v\), up to an affine
function, with \(B_0\) a unit. We exclude the finitely many
exceptional primes from the jet construction. Also require
\(v\notin\{0,1,\ldots,D+1\}\). For any fixed word and \(D\),
this removes only finitely many initial degrees \(k\), since the
exponent of the jet is a nonconstant fractional linear function
of \(k\). An arbitrary real linear twist is harmless.

Use the parameters and the averaging identity of Section~\ref{sec:amp}. Taylor coefficients and their unit factors are now
understood prime by prime and assembled by the Chinese remainder
theorem. In particular, write \(G_p=\Phi_p^{[D-1]}\) for the
Taylor coefficient of order \(D-1\), and \(g_p=G_p'\).
Then \(\Phi_p^{[D]}=g_p/D\). The exact last-coordinate
equality (M2) reads
\[
     b^D g_p(n)\equiv b'^D g_p(n')\pmod {p^e}
                 \qquad(p^e\Vert R).
\]
The penultimate restriction (M3) applies to the CRT combination of
\(b'^{D-1}G_p(n')-b^{D-1}G_p(n)\), with fixed local unit factors.
The factor \(h^2/(g,h^2)\) used there still removes all rounding
losses. It multiplies the common coefficient, independently of \(b,n\).
Here the subscript in \(g_p\) distinguishes the local derivative from
the integer \(g=A^{D+1}/q\).

At each \(p\mid R\) partition \((\mathbb Z/p\mathbb Z)^\times\)
into at most \(D\) sets on which the \(D\)-th power map is injective.
For example, take a transversal of its kernel and its translates
by that kernel. Use the largest joint color class of the averaging
primes \(b\); it retains at least a \(D^{-J}\) proportion. On the
fixed input disk \(g_p(n)\bmod p\) is a fixed unit. Consequently the
exact equality implies \(b\equiv b'\pmod p\) for every \(p\mid R\).
All pairs below satisfy this condition. For distinct primes put
\[
 t=b'/b,\quad d=(b-b',R),\quad s=R/d,\quad bn'-b'n=dH.
 \tag{G1}
\]
The divisibility in (G1) follows from the local construction below.
In particular \(d<B\) and \(s>1\), since \(R>B\) for large \(k\).

Fix \(p^e\Vert R\), omit the subscript \(p\), and write \(\theta=t-1\).
The functions \(g\) and \(g'\) are units on the input disk. There is
a unique analytic map \(w(x)\) into this disk such that
\[
        g(w(x))=t^{-D}g(x).
\]
Indeed \(g'\) is a unit, so the inverse power series of \(g\)
at the center has integral coefficients, and the multiplier is
\(1\bmod p\). Moreover \(n'\equiv w(n)\pmod{p^e}\).
The analytic function
\[
       \psi(x)=\frac{w(x)-t x}{t-1}
         \equiv -x-D\frac{g(x)}{g'(x)}\pmod p
\]
has integral coefficients locally. These assertions follow by
expanding the inverse in \(x-c_0\) and in the parameter \(\theta\);
at \(\theta=0\) one has \(w(x)=x\). Its derivative is a unit:
the monomial jet gives
\[
       \psi'(x)\equiv -1-\frac D{v-D}=-\frac v{v-D}\pmod p.
\]
In this computation \(D\ge3\), so differentiation removes the
affine part of the jet. Thus \(\psi\) is bijective from the input
disk to one disk, with integral analytic inverse, and preserves
the valuation of differences there.

If \(v_p(\theta)\ge e\), then \(n'\equiv n\pmod{p^e}\), and
both \(bn'-b'n\) and the penultimate difference are divisible by
\(p^e\). Otherwise let \(j=v_p(\theta)<e\). We have
\(n'-tn\equiv\theta\psi(n)\pmod{p^e}\), proving the divisibility
in (G1). Now put \(z=dH/(b\theta)\), which is a unit multiple of
\(H\). It belongs to the image disk of \(\psi\), and
\(n\equiv n_*=\psi^{-1}(z)\pmod{p^{e-j}}\).
Define
\[
 F(x,z)=t^{D-1}G(t x+\theta z)-G(x),\qquad
 W(z)=F(n_*,z)/\theta.
\]
On these disks \(F/\theta\) is an integral analytic function,
as follows by expansion in \(\theta\). At the point \(n_*\) one
has \(t n_*+\theta z=w(n_*)\), hence \(F_x(n_*,z)=0\).
Taylor expansion gives
\[
         F(n,z)\equiv \theta W(z)\pmod{p^{2e-j}} .
\]
The analytic map \(W\) has unit first and second derivatives. In
fact, on writing \(x'=t n_*+\theta z\), stationarity gives
\[
 W'(z)=t^{D-1}g(x'),\qquad
 W''(z)=t^{D-1}g'(x')\bigl(t/\psi'(n_*)+\theta\bigr).
\]
Since \(p\mid\theta\), all the factors displayed as derivatives
are units. After division of the penultimate difference by \(d\),
the relevant phase modulo \(p^{2(e-j)}\) is thus \(W(z)\) times
a unit, with \(z\) itself a unit multiple of \(H\). There is one
possible residue of \(H\bmod p\) at each \(p\mid s\); the lower
precision output for primes where \(v_p(\theta)\ge e\) is discarded.
For fixed \(H\), \(n\) is determined modulo \(s\) by the inverse
of \(\psi\), and modulo \(b\) by (G1).

It remains to count \(H\) in an interval of length \(L=O(BX/d)\)
whose CRT phase modulo \(s^2\) falls within \(d\delta\) of an
integer. In a complete period the number is \(O(d\delta s^2+1)\):
at each prime the unit first derivative makes the local map injective
on its one disk. For an incomplete period the proof of (M4) goes
through with the same bound for each nonzero Fourier frequency.
At residual exponent one the disk has a single residue; at higher
exponent the unit second derivative gives the stationary-phase
bound on the disk. In fact the target zero residue is absent here.
Writing \(z=\psi(x)\) and expanding at \(\theta=0\) gives
\[
  W(\psi(x))\equiv (D-1)G-Dg^2/g'=-vG/(v-D)\pmod p.
\]
The final identity uses the power jet of \(G\), whose exponent is
\(v-D+1\). The right-hand side is a unit on the input disk.
Alternatively, retaining the possible zero residue costs at most
\(L/s^2+O(1)\), which is \(O(s)\), because
\[
       BX d^2\le B^3X\ll R^3 .
\]
Indeed \(\xi-\beta_D(U)\ge1/3\) throughout \(D-1\le U\le D\):
use \(\beta_D(U)\le (D-2)(1-\xi)/D\), \(\xi\ge(D-1)/(D+1)\),
and \(2(D-2)(D-3)\ge0\). The strict choice \(\beta<\beta_D(U)\)
absorbs rounding losses. We recover exactly (M5).

It remains to bound the diagonal count on a disk. Since \(g'\) is a
unit, equality of the images of \(n,n'\) modulo \(R\) forces \(n'\equiv n\bmod R\). For a nonzero difference
\(l=n'-n\), put \(c=(l,R^2)\). If \(c=R^2\), the total number
of such pairs is \(O(X^2/R^2)\). Otherwise, at each
\(p\mid R^2/c\), the analytic function
\((G(n+l)-G(n))/c\) has both its value and its derivative units,
since \(R\mid l\), \(l/c\) is a unit at such a prime, and
\(G'\) and \(G''\) are units. Each allowed nonzero residue
modulo \(R^2/c\) gives at most one class of \(n\) on the disks.
There are \(O(X/c)\) possible \(l\) for each \(c\) that occurs.
Summing gives the bound
\(O_{k,J}(X+X^2/R^2+\delta\tau(R^2)(X+X^2/R))\) used above.
Finally the proportion bound for a given \(d\mid R\) now follows
just from \(b'\equiv b\bmod d\); restricting to the largest color
class costs at most \(D^{2J}\). Divisor averaging gives the same
\(\omega_D(U)\) for this class of phases, including all the
transformed inputs whose retained jets satisfy the indicated finite
exceptions. For the original sum over units one adds the estimates
for at most \(m\) disks, an admissible \(O(M/k)\) loss.

\section{Completing the count of close coefficient pairs}
\label{sec:double-completion}

On any fixed disk of Section~\ref{sec:disk-profiles}, let \(D\ge3\) be fixed and
\(D\le U\le D+\tfrac12\). Let \(s\) be an already available generic
disk profile satisfying (D3) and \(s(2)<1/2\), and put
\(a_0=U/(D+1)\), \(L_0=2a_0-1\).
The following saving is available, with a loss
\(O_D(\log m/\log X)+\varepsilon\):
\[
 \frac{\min\{1,D+1-U+\eta\}}{D(D+1)},\qquad
 \eta=\min\left\{L_0 s(1+1/L_0),(D-2)(1-a_0)\right\}.
                                                               \tag{P1}
\]
Constants may depend on the finite input profile as in (D1).
The increment \(\eta\) comes from the derivative relation between the
two highest Taylor coefficients. After completion in both variables this
relation confines the frequencies to a line, and we may estimate the
cancellation along it.

Set \(A=\prod_{p\mid m}p^{\max(1,\lceil v_p(q)/(D+1)\rceil)}\) as
before, and write
\[
 J=A^{D+1}/q\le m^{D+1},\quad Y=X/A,\quad
 H=A/Y^D,\quad B=Y^{D-1},\quad L=A^2/X=HB.
 \tag{P2}
\]
Constant factors from integer parts have no effect. Let
\(a=\log_X A=U/(D+1)+O(\log_Xm)\).
We may assume \(\log_Xm\) is sufficiently small in terms of \(D\);
otherwise the factor \(m^{O_D(1)}\) covers the assertion.
Then \(3/4\le a<1-c_D\), \(H\ge1\), and \(B\le L\).
Choose local representatives of the primitive phase numerator \(\Phi\)
by the Chinese remainder theorem, with the necessary unit factors at
\(p\mid q\). At \(p\mid m,\ p\nmid q\) choose any integral lift.
The two highest Taylor coefficients of \(\Phi(n+Ay)/q\) have the form
\[
       \frac{f(n)}{A},\quad \frac{g(n)}{A^2},\qquad
       f=Jf_0=J\Phi^{[D]},\quad g=Jg_0=J\Phi^{[D-1]},
       \qquad g'_0=Df_0.                                    \tag{P3}
\]
These formulas mean compatible local analytic functions, reduced at
the indicated moduli. The derivatives needed at conductor primes are
units before multiplication by \(J\).

Let \(\mathcal M\) count the close pairs of \cite[Lemma A.9]{Wooley},
keeping only the last two coefficient conditions. Enlarge the interval
indicator to a nonnegative smooth majorant of width \(O(X)\), equal to
one on the original interval. Let \(r\) be the signed residue of
\(f(n)-f(n')\bmod A\). The first condition gives \(|r|\le C H\).
For \(r=0\), the diagonal and the quantity \(\mathcal N_1\) of
\cite[Lemma A.8]{Wooley}, with \(r_1=A/(A,J)\),
\(r_2=A^2/(A^2,J)\) and \(\delta\ll B^{-1}\), give
\[
  \mathcal M_0\ll m^{O_D(1)}X^\varepsilon
        \left(X+X^2/A^2+B^{-1}(X+X^2/A)\right)
       \ll m^{O_D(1)}X^{1+\varepsilon}.
 \tag{P4}
\]
Indeed \(A^2\ge X\) and \(B\ge Y\). The disk proof of that counting lemma
uses only the valuation and Hensel properties established above.

For \(r\ne0\), majorize the second condition by a constant times a
normalized Fej\'er kernel of degree \(\lfloor cB\rfloor\), with a small
absolute \(c>0\); its Fourier coefficients are \(O(B^{-1})\).
Write \(K_r(b)\) for the resulting smoothed sum over \(n,n'\) on the
disk subject to \(f(n)-f(n')=r\bmod A\), with phase
\(\exp(2\pi i b(g(n)-g(n'))/A^2)\). For \(b=0\) each \(n\) gives
\(O(J(1+X/A))\) choices for \(n'\), by the injectivity on the
disk after division by \(J\). Its contribution per \(r\) is
\(O(JXY/B)\). Here \(Y/B=Y^{2-D}\) saves at least
\(X^{-1/8+O_D(\log_Xm)}\).

\paragraph{The Fourier line.}
For \(br\ne0\), complete both sums modulo \(A^2\). Each normalized
Fourier weight is
\[
    O_N\bigl((X/A^2)(1+|h|/L)^{-N}\bigr)
\]
by Poisson summation. We work on \(|h|,|h'|\le L X^\varepsilon\);
the tails are arbitrarily small on increasing \(N\). The centering
exponentials of the two weights are constant on an exact line
\(h+h'=\mathrm{constant}\). Their remaining smooth factors have bounded
total variation after extracting their common size.
Write \(n=u+Av\) in the complete transform. Summing in \(v\bmod A\)
forces \(h+Db f(u)=0\bmod A\); the second sum similarly forces
\(h'-Db f(u')=0\bmod A\). Consequently
\[
                   h+h'=-Db r.                                \tag{P5}
\]
The stationary conditions initially give (P5) modulo \(A\). But
\(BH=L\), and \(L X^\varepsilon=o(A)\) for fixed \(D\), so on this
range (P5) is an equality of integers.
Let \(j_0=(J,A)\), \(d=(bJ,A)\). Then \(d\mid h\).
For each \(h\), the first stationary condition leaves at most \(d\)
choices of \(u\bmod A\) on the disk. Given \(u\), at most \(j_0\)
choices of \(u'\) survive the prescribed difference \(r\). At any
prime absent from \(q\), \(J\) is divisible by the full local factor
of \(A\), as required for these bounds. The absolute complete coefficient
is thus at most \(A^2 d J\).
Since \(d\le J|b|\ll J B\le J L\), summing over
\(O(1+LX^\varepsilon/d)\) indices proves the uniform estimate
\[
              |K_r(b)|\ll J^2 X^{1+O(\varepsilon)}.            \tag{P6}
\]
Group the nonzero \(b,r\) by \((b,A)\) and \((r,A)\), and put
\(\Gamma=(b,A)(r,A)\), \(\gamma=\log_X\Gamma\). Each of the at most
\(\tau(A)^2\) groups contains \(O(BH/\Gamma)\) pairs; \(\tau(A)\)
is bounded in terms of \(k\) and the number of marks. For
\(\gamma\ge\eta\) this count already supplies the required saving in (P6).

\paragraph{Cancellation along the line.}
Suppose now that \(\gamma<\eta\). Discard \(r\) unless
\(j_0\mid r\). Let \(r_0\) be the residue modulo \(A/j_0\) defined by
\((J/j_0)r_0=r/j_0\bmod (A/j_0)\).
On the support of the two stationary conditions in (P5),
\(f_0(u)-f_0(u')\equiv r_0\bmod(A/d)\). The omitted congruence
modulo \(A/j_0\) is therefore imposed exactly by averaging
\[
 \exp\!\left(2\pi i\,\nu
       \frac{f_0(u)-f_0(u')-r_0}{A/j_0}\right),
                      \qquad 0\le\nu<d/j_0 .
 \tag{P7}
\]
The stationary conditions are unchanged by this insertion, since its
conductor divides \(A\). Formula (P7) holds equally on any set of prime
factors, by the Chinese remainder theorem. On the factors on which we
use it, the complete coefficient is an average of products of conjugate single-variable Fourier
transforms of the same phase with numerator
\(T_\nu=bJg_0+A j_0\nu f_0\) modulo \(A^2\), at frequencies
\(h\) and \(h+Db r\), up to a constant of modulus one.

Factor \(A=A_{\rm c}A_{\rm b}\) into coprime factors. Assign \(p^\alpha
\Vert A\) to \(A_{\rm c}\) exactly when
\(\alpha>v_p(bJ)\) and \(\alpha>v_p(r)\). Prime by prime,
\[
              A_{\rm b}\le J(b,A_{\rm b})(r,A_{\rm b}),\qquad
              d_{\rm c}:=(bJ,A_{\rm c})\le J(b,A_{\rm c}).
 \tag{P8}
\]
When \(p^\alpha\Vert A_{\rm c}\) and \(\beta=v_p(bJ)\), each complete
Fourier transform vanishes unless \(p^\beta\mid h\). After division
by \(p^\beta\), the local phase has modulus \(p^{2\alpha-\beta}\).
Its jet is that of a unit multiple of \(g_0\), since
\(\alpha>\beta\). Stationary phase on the disk gives two factors, each
of absolute value \(p^{\alpha+\beta/2}\), whose phases are the same
Legendre phase evaluated at two translated arguments. Locally their
arguments are affine functions, with the same unit slope, of
\(w=h/d_{\rm c}\) and \(w+Db r/d_{\rm c}\). If the congruence
in \(r\) has solutions on the disk, \(v_p(r)\ge v_p(J)+1\):
the first derivatives are integral and the two initial residues agree
modulo \(p\). Thus the translation has valuation
\(v_p(r)-v_p(J)\ge1\). Dividing its phase difference by this
translation differentiates the Legendre jet modulo \(p\). The resulting
core sum in \(w\) has modulus
\[
             Q_{\rm c}
              =\prod_{p^\alpha\Vert A_{\rm c}}
                        p^{2\alpha-v_p(b)-v_p(r)}
              =\frac{A_{\rm c}^2}{(b,A_{\rm c})(r,A_{\rm c})}.
 \tag{P9}
\]
If the incoming power is \(v\), the successive powers here are
\(v-D+1,\ (v-D+1)/(v-D)\), and \(1/(v-D)\).
Unit affine rescalings of the local variable preserve these jets.
For any fixed nesting of (P1), (D4) and (D5), each operation requires
only finitely many more Taylor coefficients than its output jet. The new map
\(v\mapsto1/(v-D)\) has determinant \(-1\). A finite composition remains
nonconstant, so its poles and the forbidden values of the retained jets
exclude only finitely many degrees \(k\). For each remaining \(k\) the
marked primes eventually avoid the fixed bad primes.

It remains to account for the primes in \(A_{\rm b}\). Both the disk
condition and the prescribed difference factor prime by prime.
We may therefore keep the two variables coupled in the local kernels
at these primes. Write \(d_{\rm b}=(bJ,A_{\rm b})\), so that
\(d=d_{\rm c}d_{\rm b}\). The two elementary lift counts used for
(P6), on these prime powers alone, bound the product of the coupled
kernels by \(A_{\rm b}^2d_{\rm b}J\), supported on \(d_{\rm b}\mid h\).
As a function of \(h\) on (P5) it has period \(A_{\rm b}^2\).
Consequently on writing \(h=dw'\), its period is
\(A_{\rm b}^2/d_{\rm b}\). On restricting \(w'\) to one such
progression the length is \(N=L/(d_{\rm c}A_{\rm b}^2)\), up to
\(X^{O(\varepsilon)}\), and the step in the core variable is a unit at
every core prime. With \(l=\log_X N,\ z=\log_X Q_{\rm c}\), (P8)--(P9) give
\[
 l\ge L_0-2\gamma-O_D(\log_Xm),\qquad
 1-\gamma\le z-l\le1+O_D(\log_Xm).
 \tag{P10}
\]
Indeed \(d_{\rm c} A_{\rm b}^2\le J^3\Gamma^2\) since the factors
in \(A_{\rm b}\) and \(A_{\rm c}\) are coprime. Also
\(Q_{\rm c}/N=X(J,A_{\rm c})/(r,A_{\rm c})\) exactly;
the definition of the core includes \(v_p(bJ)<v_p(A)\).
For the finite input profiles used here \(s(2)<1/2\); by monotonicity
\(\eta\le L_0s(2)\), so \(l\) is bounded away from zero. Apply (D1)
with the input profile \(s\) at \(V=z/l>1\) to the difference phase.
Allowing \(m^{O_D(1)}X^{O_D(\varepsilon)}\), the complete
core amplitude is \(A_{\rm c}^2d_{\rm c}\) times the resulting
one-dimensional sum. Multiplying by the two Fourier weights, summing
the progression bounds and applying partial summation yields
\[
 |K_r(b)|\ll m^{O_D(1)}X^{1+O_D(\varepsilon)} N^{-s(z/l)}.
 \tag{P11}
\]
For the prefactor, the identity
\[
 (X/A^2)^2\,A_{\rm c}^2 d_{\rm c}\,A_{\rm b}^2 d_{\rm b}\,
       (A_{\rm b}^2/d_{\rm b})\,N=X
\]
retains the saving from the period of the coupled kernel.
On an affine piece \(s(V)=pV+b_1\), the function
\(h(l)=l\,s(1+1/l)\) has slope \(p+b_1\), between zero and \(1/2\)
by (D3). Also \(|p|\le1/2\). Applying (P10) first to \(z-l\) and
then to \(l\) gives the total saving of each gcd group:
\[
 \gamma+l\,s(z/l)\ge\gamma+h(l)-O_D(\log_Xm)
                 \ge h(L_0)-O_D(\log_Xm)\ge\eta-O_D(\log_Xm).
\]

Combining (P4), the zero frequency, the divisor tail in (P6), and
(P11), and summing with Fourier weights \(O(B^{-1})\), gives
\[
     \mathcal M\ll m^{O_D(1)}X^\varepsilon
                    \bigl(X+HX^{1-\eta}\bigr).
\]
Since \(H=A^{D+1}/X^D=JX^{U-D}\), substitution in
\(|S|/X\ll X^\varepsilon(\mathcal M/X^2)^{1/[D(D+1)]}\),
as in \cite[Lemma A.9]{Wooley}, proves (P1).
\section{The numerical certificate}\label{sec:num}
For the comparison bound \(6.256096135\), the initial profile uses \(\sW\) through \(U=10\), the falling degree-ten line through \(U=11\), and zero beyond. The calculation for Theorem~\ref{thm:main} uses the larger seed and the additional estimates specified below. A round keeps the current profile and adjoins its two transforms. On a segment \(g(u)=a u+b\), the new lines and their domains follow from
\[
 \begin{array}{c|c|c}
 &\text{image of the old argument }u&\text{new slope and intercept}\\ \hline
 A&u+1-g(u)&\displaystyle\frac{a}{2(1-a)},\
                         \frac{b-a}{2(1-a)}\\[4pt]
 B&u/(u-1)&a+b-\tfrac12,\quad 1-b .
 \end{array}
\]
Completion fills the interval before the first image point for \(A\),
whereas \(B\) reverses the order of the intervals. All the segments
remain rational. Once their intersections have been computed, a comparison
at one rational interior point of each piece determines the envelope.

Estimate \eqref{eq:ampcurve} is available both directly and through its extension in Section~\ref{sec:generic-amplification}. At an integer cutoff the saving is \(1/[D(D+1)]\). In taking the maximum of estimates available over different intervals the certificate requires a continuous, nonincreasing profile. This condition ensures that a step of size \(M\) has the claimed saving for \emph{every} reduced denominator up to \(X^M\).

For \(D\ge4\) and \(D\le U\le D+1\), a convenient infinite continuation takes the maximum of
\[
   \frac{D+1-U}{D(D+1)}
    \quad\hbox{and}\quad
   \frac{2(D+1)-U}{(D+1)^2(D+2)} .
\]
The second line is \eqref{eq:ampcurve} with degree \(D+1\). These lines intersect at
\[
 U=(D+1)\frac{D^2+D+2}{D^2+2D+2},
 \qquad s(U)=\frac1{D^2+2D+2}.
\]
Using \eqref{eq:logpiece} on the two segments gives their combined contribution
\begin{equation}\label{eq:tailterm}
 T_D=\frac1{D+1}\log\frac{(D^2+D+2)(D+1)(D+2)}{D^4}.
\end{equation}
In comparison, \eqref{eq:tailshape} contributes \(2\Lambda_D=2(D+1)^{-1}\log(1+2(D+1)/D^2)\). Their exact difference
\[
 2\Lambda_D-T_D=\frac1{D+1}
 \log\!\left(1+\frac{D^2}{(D^2+D+2)(D+1)(D+2)}\right)
\]
is positive. Thus the new averaging step improves the limiting cost in every one of these conductor intervals.

The first-version calculation starts with Wooley's profile through degree 16.
We adjoin the estimate from Section~\ref{sec:generic-amplification} through
this degree and replace the envelope by its running minimum from the left.
Three rounds follow. Each starts with the current base and forms its
envelope with the transforms (D4) and (D5) through depth 16. Using this envelope
on the right of (P1), for \(3\le D\le15\), we adjoin the output of (P1)
to the base that entered the round and take the running minimum. Thus each application of (P1) draws on estimates
available before the round began.

After these rounds we apply (D4), (D5) to depth 28 and restore the ordinary
Wooley estimates through degree 32,768. We adjoin the direct prime-multiplier
estimate through degree 32,768 and one final application of (P1) for
\(3\le D<32768\) using the last established disk profile, then take the
running minimum. The splice at \(U=32768\) joins the infinite continuation
\eqref{eq:tailterm}. The seed is \(u_0=141/79\), \(t_0=17/79\). Of the
137,468 exact finite cells, 93,606 falling cells contribute after the
seed. We sum \eqref{eq:tailterm} directly for \(32768\le D<50000\).
The exact outward enclosure for this particular upper-bound expression is
\[
\begin{aligned}
6.2196801874486599377242995423&\le C(s)\\
&\le 6.2196801874486990509421694737.
\end{aligned}
\]
Equation \eqref{eq:price} and the upper endpoint give $\Glim\le\BestCeiling$.

The verifier uses only integers and fractions. To enclose \(\log x\), it extracts a power of two, writes \(y=(x-1)/(x+1)\) for the reduced argument in \([1,2]\), and sums the positive series \(2\sum_{j\ge0}y^{2j+1}/(2j+1)\). The first omitted term divided by \(1-y^2\) bounds the remainder. Each weighted term is rounded outwards on a grid of spacing \(10^{-28}\). The infinite tail is bounded analytically. For example, \(0\le 2/[D(D+1)]-\Lambda_D\le 4/[3D^3(D+1)]\), obtained by integrating \(2-\frac{\mathrm d}{\mathrm dt}\log(1+2t+2t^2)\) from \(0\) to \(1/D\). Formula \eqref{eq:tailterm} then allows a further comparison with a convergent elementary tail. These enclosures account for truncation as well as numerical evaluation.

The first-version enclosure begins with the moment and representation
arguments of \cite{Davidson}, the mean-value and spacing estimates of
\cite{Wooley}, and the conductor estimates proved above. From these
inputs the verifier constructs the profile and evaluates \eqref{eq:price}.

\section{The exact supporting line in the limiting profile}\label{sec:tail}
Write $H(V)$ for the saving in the transformed phase of logarithmic
conductor $V$ in the refined construction of \cite{field}. Its piecewise
affine bounds enter the marked-moment recurrence of
Section~\ref{sec:transfer}. The refined construction retains the Fourier
estimate on stationary annuli and the modulus left after an arithmetic
shift. We start from its outward enclosure, as distinct from the initial
profile evaluated in Section~\ref{sec:num}.
With the analytic estimates of \cite{field}, the limiting classical coefficient satisfies
\[
             \limsup_{k\to\infty}G(k)/k\ \le\ 6.216216301169 .
\]
The old certified price lay between $6.2162163018144242$ and
$6.2162163019127078$, so the change is a strict improvement in the
underlying profile.

The degree-four annular Fourier cell followed by one $A$-process
in Davidson's refined price calculation has the exact equation
\[
 H(V)\ge g-f(V-2),\qquad
 g=16/93,\quad f=61/372,\qquad
 248/125\le V\le124/59.
\]
Indeed the fixed degree-four Taylor line is $3V/250$. Its annular
$B$-transform has slope and intercept $(-61/125,1)$, and its
$A$-transform is $1/2-61V/372$. The cited endpoints belong to the single cell returned by the
preprint's \texttt{core\_cells(2, True, critical\_degree=4)} which
contains $2$. The former tail used $g_0=43/250$, $f_0=7/40$.
Keep the remainder of the certificate. Put $x=U-D$,
$a=2(D+x)/(D+1)-1$, and
\[
 B_D(x;g,f)=\frac{(g+f)a-f-x}{D+g+2f}.
\]
For $D\ge385$ adjoin the mixed saving $(1+B_D)/(D(D+1))$
on the same interval $-1\le x$ as before, while $B_D\ge0$.
All the parameter tests from the original tail continue to hold.
Indeed $g<863/5000$ and $f>3/20$, so the one-multiplier
support line still dominates the mixed one. When $B_D\ge0$,
$x\le g$ and $B_D\le(1+g)/384$. Also $a\ge381/385$.
Thus
\[
 2\le 1+\frac{1+B_D}{a-B_D}\le \frac{41}{20},\qquad
 a-B_D>2g,\quad 1-g>4/5,\quad 2g<1-6/385 .
\]
For example, $x+D B_D=(g+f)a-f-(g+2f)B_D$ is between zero
and $g$ by these same bounds. These inequalities verify the mixed,
zero-frequency, and length constraints with strict room as in the
original proof. On entering a new degree at $D-1$ the additional
line is below the preceding degree's plateau, since
$(1+g)/D<2/(D-1)$; at the first splice $U=384$ the old certified
ordinate also exceeds this line. At its other endpoint it rejoins
the old single-multiplier cap or is covered by the single-multiplier
line with the new parameter. More explicitly, at the zero of $B_D$
the relation $x=(g+f)a-f$ and the stronger single-multiplier
support imply that the single-multiplier line is still on its plateau.
Taking the maximum with the old profile therefore yields a continuous,
nonincreasing improvement. The seed crossing and growing-conductor bridge remain available.

Here is an explicit lower bound for the saving in normalized price.
For $D\ge386$ the old profile is precisely its old mixed line on
$I_D=[D-41/50,D+17/100]$. To check the left endpoint, on the preceding
degree its falling single-multiplier line is already below the
next-degree mixed line at $U=(D-1)+9/50$. To check the right endpoint
use $B_D(17/100;g_0,f_0)>0$. Each is an inequality between
rational functions; clearing denominators gives polynomials in
$D-386$ with nonnegative coefficients and positive constants.
On $I_D$, $B_D(x;g,f)\ge B_D(x;g_0,f_0)$, as is checked at the
two endpoints. Both are affine and decreasing in $x$. Integration
by parts in the original price expression shows that the gain on
these intervals can be bounded below by integrating
$2\log(s_{\rm new}/s_{\rm old})/U^2$. On a given interval use
$\log((1+b)/(1+c))\ge(b-c)/(1+b)$, put the largest value
of $b$ in the denominator and the largest $U$ in $U^2$,
and integrate the affine numerator by the midpoint rule, which is
exact here. The resulting lower bound on the $D$th increment is
\[
 R_D=\frac{99000(40D^2+37286D+5499)}
 {(100D+17)^2(500D+261)(9300D^2+23176D+2501)} .
\]
Direct integer addition, rounding each summand down, gives
\[
 10^{-27}\sum_{D=386}^{200000}\lfloor10^{27}R_D\rfloor
     =0.000000000743887279515002276 .
\]
Subtracting this from the original certified upper endpoint gives
$6.2162163011688204378108368917$. The calculation counts only
these tail intervals. It also raises the old finite prefix at
$U=384.5$, where even the change of height alone raises the
ordinate by more than $7.43\,10^{-13}$.

\section{Thirty seventh powers}\label{sec:thirty-sevenths}
Wooley proved $G(7)\le31$ in \cite{W16}. We use the even moments of
Vaughan and Wooley \cite[\S9]{VW00} to obtain the full moment bound
$\mu(83/4)\le14.2715994993$. Two shortenings then give a minor-arc
estimate for one ordinary and twenty-nine marked variables.

Put $e(t)=\exp(2\pi i t)$ and $\mathcal A(X,R)=\{n\le X:p\mid n\Rightarrow p\le R\}$. For each completely multiplicative $\chi$ with $|\chi|\le1$, put
\[
 f_\chi(\alpha;X,R)=\sum_{n\in\mathcal A(X,R)}\chi(n)e(\alpha n^7).
\]
A uniform permissible exponent means that $\int_0^1|f_\chi|^s\ll_\epsilon X^{\mu(s)+\epsilon}$ for all these twists and all $R\le X^{\eta(\epsilon)}$. Full-circle even moments of the ordinary smooth sum give the same initial bounds for this family by expansion and positivity. H\"older interpolation is also uniform.

\subsection{The real first step with multiplicative twists}
We explain how to use the real first step of \cite[Lemmas 2.2, 2.3 and 3.3]{WConvex}. Form the first pair in $|f_\chi|^2|f_\chi|^{s-2}$. A common divisor $d$ contributes the scalar $|\chi(d)|^2$. In the large-gcd case, M\"obius inversion as in (2.12)--(2.13) gives two sums at scale $P/c$, $c>D$. H\"older and the uniform $s$th exponent bound the contribution by
\[
 P^{\mu(s)+\epsilon}\sum_{c>D}c^{-2\mu(s)/s}.
\]
For $\mu(s)>s/2$ this gives a strict saving upon choosing $D=P^\delta$. When $P/c$ is below $P^\xi$, a trivial bound costs $P^{O_s(\xi)}$; choose $\xi$ after $\delta$, and the smoothness parameter after $\xi$. This also justifies use of permissible exponents at all shorter scales. The part with the second root at most $M$ costs $PM\int|f_\chi|^{s-2}$.

In the remaining case the canonical smooth factorization $w=uv$ in (2.17)--(2.19) gives a scalar $\overline{\chi(u)}$ and the common shortened sequence $\overline{\chi(v)}$. M\"obius extraction of the additional divisor $e$ of both variables gives the scalar $|\chi(e)|^2$. All these scalars are bounded by one. The $u$-coprime sum in Lemma~2.2 obeys the same bound after inserting $\sum_{a\mid(n,u)}\mu(a)$, since $n=an'$ extracts $\chi(a)$. H\"older thus gives the three factors (2.23)--(2.26) with uniform estimates. The variable upper endpoint of the shortened sum is a maximum of initial partial sums of a single sequence for each fixed $d,e,\pi$. The maximal inequality in Lemma~3.2 is uniform in the Fourier coefficients. On a fibre of $u^7$, averaging the squared modulus of the coprime sum gives a sum of nonnegative squared norms over the unit seventh-power classes. Each has at most $O_\epsilon(u^\epsilon)$ unit preimages. Cauchy's inequality within the class yields the diagonal and the off-diagonal kernel $K_\chi$ of (3.13)--(3.15) with weights $\chi(x)\overline{\chi(y)}$ in the latter.

Here the dependence on the moving endpoint can be removed even inside
the mixed integral. If $Q$ is the maximal endpoint, $D_Q(\beta)=
\min(\lfloor Q\rfloor+1,(2\|\beta\|)^{-1})$, then Fourier inversion
of an interval bounds the maximal partial sum by
$\int_0^1 D_Q(\beta)|f_{\chi,\beta}(\alpha)|\,d\beta$, where
$f_{\chi,\beta}=\sum_{n\in\mathcal A(Q,R')}\chi(n)
e(\alpha n^7+\beta n)$, with the smoothness cutoff $R'$ of that
step. Jensen's inequality followed by expansion and orthogonality
gives
\[
 \int_0^1|K_\chi|^2\widetilde f_\chi^{\,2w}
 \ll_w (\log(2Q))^{2w}
 \int_0^1|K_1(\alpha)|^2 |f_1(\alpha;Q,R')|^{2w}\,d\alpha .
\]
Indeed, for each fixed $\beta$ each summand in the expanded integral
has absolute value at most one, and its frequency equation is the
ordinary unweighted equation. This is the whole-circle positive count
to which one may apply subsequent unweighted differencing or
major/minor-arc estimates. 

Here is the recursion for all the rows used below. The real first
differencing step has parameter $t=1$. Write $u$ for its moment
order, $J$ for its depth, and $b_1$ for its initial even mixed order.
Put
\[
 S_i=\sum_{m=1}^i\phi_m,\qquad q_i=1-S_i,\qquad
 h_i=i-6S_i,\qquad
 b_i=b_1-2(i-1)\quad(1\le i<J).
\]
Thus $P^{q_i}$ is the scale of the shortened smooth sum, while
$P^{h_i}$ is the exponentiated size of the product of all the shift
ranges and multiplier ranges at level $i$. Set $p=b_{J-1}$.
The even mixed mean after the first step has nonnegative
unweighted solution count as a majorant, by orthogonality.
For this mean one uses the classical efficient differencing
inequality of Vaughan and Wooley,
\emph{Further improvements in Waring's problem, IV}, Lemma~2.2,
using the squared mixed factor of \cite[proof of Lemma~2.2, (2.9)]{VW00}.
At the last level the second and fourth moments of the auxiliary sum have
exponents $K_1=1+h_J$ and $K_2=2+3h_J$. The parameters of each row satisfy
case (Ib) of \cite[Theorem~3.4]{VW00} as verified below.

For the stated $c$ set $a=2(1-c)-1/2$, $b=1/2-(1-c)$.
The identities $a+b+c=1$ and $2a+4b=1$, with nonnegative
weights, give the upper exponent
\[
 T=aK_1+bK_2+cq_J\mu(p/c)
\]
by H\"older's inequality. For $D_i(w)=1+h_{i-1}+\phi_i+q_i\mu(w)$,
start at $Y_J=\max\{T,D_J(p)\}$. Working backwards from
$i=J-1$ to $i=2$, set
\[
 Y_i=\max\left\{ D_i(b_{i-1}), \frac{q_i\mu(2b_{i-1}-b_i)+h_i+(b_i-1)\phi_{i+1}+Y_{i+1}}2\right\}.
\]
Here $D_i$ is the diagonal term and the second branch follows
by Cauchy's inequality on the remaining terms. The resulting
output bound at order $u$ is the maximum of
\[
\begin{gathered}
 1+\phi_1+\mu(u-2),\qquad
 1+q_1\mu(u-2)+(u-2)\phi_1,\\
 (u-3)\phi_1+
 \tfrac12\{h_1+(b_1-1)\phi_2+Y_2+q_1\mu(2(u-2)-b_1)\}.
\end{gathered}
\]
In particular, the first exceptional branch is explicitly retained.
In these formulas all real inputs are bounded by H\"older interpolation
between previously established exponents. Rows with the same round
number may be evaluated independently.

\paragraph{The divisor in the real first step.}
We verify the off-diagonal term in Wooley,
\emph{Breaking classical convexity in Waring's problem},
(3.2)--(3.5), with $s=u$ and $t=1$. Its weight, including the
outer power of $M_1$, is
\[
 M_1^{u-3}\sum_{d\le D}\sum_{\pi\le R}\sum_{e\le P/M_1}
           d^{\,2-u/2}e^{\,u/2-1}T_1(d,\pi,e).
\]
The separate diagonal term is covered by his (3.14)--(3.15).
Write $M_1=P^{\phi_1}$, $D=P^\gamma$, $R\le P^\eta$,
$Y=P/(de)$, and $A_1=M_1/d$. Every summand of his off-diagonal
sum $K$ has $m\in(A_1,A_1R]$, $m$ smooth, and
$1\le y<x\le Y$, $m^7\mid x-y$. Thus $K$ vanishes unless
$Y>A_1^7$. The shortened smooth sum has length $Y/A_1$.

At fixed $d,\pi,e$, apply Cauchy's inequality with smooth moment
orders $v=2(u-2)-b_1$ and $b_1$. The former is bounded at length
$Y/A_1$ by Wooley's Lemma~3.2, also for the twists under consideration.
For the latter, the integral involves $|K|^2$ and the even power
$b_1$ of a shortened smooth sum. The maximum over the upper cut-off
can be removed by Fourier completion at a logarithmic cost.
Orthogonality in this even mixed mean permits one to take absolute
values of all coefficients in the solution count. Put $z=x+y$ and
$h=(x-y)/m^7$. Then
\[
 2^7m^{-7}(x^7-y^7)=\Psi_1(z;h;m),\qquad
 z\le2Y,\quad 1\le h\le Y/A_1^7.
\]
Multiplying the equation by $2^7$ doubles each of its smooth
variables. They remain smooth. Dropping the resulting support
restrictions and the coprimality and parity conditions now gives the
standard even mixed count at base $X=2Y$, first modulus $A_1$
and shortened length $X/A_1$. Indeed $A_1<m\le A_1R$, precisely
the modulus range in Vaughan--Wooley IV, (2.1). Their proof of
Lemma~2.2, in particular the step (2.9), bounds this squared mixed
mean by the indicated diagonal and next-level terms. Choose each
later modulus $A_i=X^{\phi_i}$, $2\le i\le J$.

First put $d=1$ and write $\beta=\log_P(P/e)$. Up to constants,
the modulus exponents to base $P$ become
$\psi_1=\phi_1$, $\psi_i=\beta\phi_i$ for $i\ge2$, with
$\beta_0=7\phi_1\le\beta\le1$. In the preceding recursion use
\[
 \begin{gathered}
 S_j=\sum_{i\le j}\psi_i,\qquad q_j=\beta-S_j,\qquad h_j=j\beta-6S_j,\\
 K_1=\beta+h_J,\qquad K_2=2\beta+3h_J,\qquad
 D_j(w)=\beta+h_{j-1}+\psi_j+q_j\mu(w),
 \end{gathered}
\]
and use $\psi_i$ for $\phi_i$ in all mixed branches. Write $Y_2(\beta)$
for the resulting backward recursion. A complete dyadic $e$-interval,
including the number of its members and their weights, costs at most
$P^{\sup C(\beta)+\epsilon}$, taking the supremum over that interval, where
\[
 C(\beta)=(1-\beta)u/2+(u-3)\phi_1+
 \tfrac12\{h_1+(b_1-1)\psi_2+Y_2(\beta)+q_1\mu(v)\}.
\]
Every term before a maximum is affine in $\beta$, or a nonnegative
sum of an affine function and an earlier maximum. Hence $C$ is convex.
The verifier checks the Vaughan--Wooley hypotheses and evaluates the
bound at both endpoints. For each auxiliary moment with positive weight,
$1\le\ell\le2$ and $1\le J\le6-\ell$. It checks (Ib) in the geometry
$(\alpha)$, $(\beta)$ or $3S_J\le\beta$, as appropriate, and either
$J\le1+\lfloor(7-J-\ell+1)/2\rfloor$ or
\[
 S_i+7(\psi_{i-1}+\psi_i)\le2\beta\qquad(3\le i\le J).
\]
These are affine inequalities in $\beta$. If increasing auxiliary
excesses are specified, the trivial permissible exponents $2r$ give
increasing differences $r$, whose values do not enter (Ib).

Finally put $\rho=\log_P d$. In the actual parameters
$\log_P X=\beta-\rho+O(1/\log P)$ and
$\log_P A_1=\phi_1-\rho$. Nonemptiness gives the exact condition
$\beta>7\phi_1-6\rho$. Consequently the logarithms of all the
ranges above differ by $O(\gamma+1/\log P)$ from their values at
$\max(\beta,\beta_0)$. The bound $A_1\le X^{1/7}$ follows directly
from nonemptiness, including at this endpoint. The strict ordering
and the slack in (iii) persist for sufficiently small $\gamma$.
Uniformity can be seen by rounding $\log_X A_1$ down on a fixed
mesh of width $\delta$, retaining all later exponents $\phi_i$.
Replacing $R$ by $RX^\delta$ covers the original modulus interval.
The shift and smooth-variable ranges increase, so the same even
count is an upper bound. The finite mesh costs $O(\delta)$ in the
exponent, and $\eta,\delta$ can be taken small enough for each
inherited smooth mean. The sums over $d,\pi$ cost at most
$P^{\gamma+\eta}$, since $2-u/2<0$, and only $O(\log P)$ dyadic
$e$-intervals occur. This proves the row estimate with
$O_u(\gamma)+\epsilon$ in its exponent. Wooley's contraction
(4.4)--(4.8), with $\gamma$ fixed first and then made arbitrarily
small, gives the claimed permissible output.

\subsection{A certificate from the Vaughan--Wooley even moments}

The fractional input is obtained from the printed
even exponents of R.~C.~Vaughan and T.~D.~Wooley,
\emph{Further improvements in Waring's problem, IV: higher powers},
Acta Arith. \textbf{94} (2000), 203--285, \S9.
Start with $\mu(0)=0$, $\mu(2)=1$, $\mu(4)=2$ and
$\mu(2s)=\lambda_s$ from their seventh-power table for $3\le s\le16$.
For example, $\lambda_{10}=13.6055676$ and
$\lambda_{12}=17.2932208$. Orthogonality transfers these initial
bounds to completely multiplicatively twisted smooth sums.

With the same normalization and recursion as above, ten successive
rounds use respectively
\[
  27,\ 39,\ 39,\ 38,\ 39,\ 39,\ 34,\ 24,\ 10,\ 1
\]
rational parameter rows. At every row the first differencing parameter
is $t=1$. The depth is $2$, $3$ or $4$, and the two auxiliary moments
have orders $2$ and $4$. Each round uses the convex envelope from the
end of the preceding round. The verifier checks Theorem~3.4(Ib) of
Vaughan and Wooley at both ends of the divisor-scale interval, and
inserts the larger of the two resulting off-diagonal exponents before
taking any new convex envelope. All stage outputs are rounded upwards
on the $10^{-10}$ grid.

The final bound is
\[
 \mu(83/4)\le
 \frac{142715994993}{10000000000}=14.2715994993,
 \qquad \mu(83/4)-(83/4-7)\le0.5215994993 .
\]
Together with the full twenty-fourth moment from the same
Vaughan--Wooley table, this is sufficient in the height calculation below. The ten rounds use $290$ witnesses.
Their complete data are in \texttt{vw2000\_rows.json}.
The ancillary file \path{certificates/seventh/verify_vw2000.py} replays these computations.

\subsection{A fixed family of marked roots}

Fix the initial root scale $P$ and a sufficiently small $\eta>0$.
Choose $J$ disjoint prime windows with exponents in $(\eta/2,\eta)$
so that for all choices $p_j$ in them,
\[
 P^{1-\eta/3}<\prod_{j=1}^{J}p_j<P^{1-\eta/4}.
\]
For example take a sufficiently large $J$ with
$(1-7\eta/24)/J\in(\eta/2,\eta)$, choose distinct centers near
that number having their sum $1-7\eta/24$, and choose small fixed
positive widths. Let $w$ be smooth with compact support in
$(0,\infty)$; take $w\geq0$ positive on an interval for the
representative sum. Restrict the window primes to $p\equiv3\pmod4$ and $p\equiv2\pmod\ell$ for each odd prime $\ell$ dividing a stationary exponent or residual odd degree in the rational conductor tests of \cite{field}. The Chinese remainder theorem and the prime number theorem in progressions give positive reciprocal mass in every fixed window. Use every positive root $x$ with coefficient
$w(x/P)$ and exactly one prime factor, counted with multiplicity,
in each window. The residual integer $x/(p_1\cdots p_J)$ is
$O(P^{\eta/3})$, so contains no window prime. It ranges over an
interval of length comparable to $P/\prod p_j\gg P^{\eta/4}$.
The sum has mass $\asymp P$ by summing these unrestricted cofactors
and the reciprocal prime sums in the fixed windows. For every fixed
major-arc modulus all window primes are eventually units. The ordinary
cofactor Poisson estimate thus gives the same complete-sum kernel
as in the marked construction; the smooth weight on the cofactor
is exactly $w(z/(P/\prod p_j))$. In the standard uniform
polylogarithmic major-arc range the cofactor length still exceeds a
fixed power of $P$.

If some labelled primes have been fixed and removed, let $m$ be
their product, $Y=P/m$, and $I$ be the set of remaining windows.
The child coefficient at $n$ is $w(n/Y)$ times the indicator of
exactly one occurrence in each $j\in I$ and zero occurrences in the
removed windows. All prime factors of $n$ are at most $P^\eta$.
Additional coprimality masks $p\nmid n$ can be imposed by setting the
twist to zero at those primes. Indicator extraction is exact. If
$\boldsymbol z\in\mathbb T^I$ and $\chi_{\boldsymbol z}(p)=z_j$
on permitted primes in window $j\in I$, is zero on disallowed primes in those windows, on forbidden primes and removed windows,
and is one at the remaining primes, then
\[
  \int_{\mathbb T^I}\!
    \left(\prod_{j\in I}\overline{z_j}\right)
    \chi_{\boldsymbol z}(n)\,d\boldsymbol z
   =\mathbf 1_{\{\text{all the count and coprimality restrictions on }n\}} .
\]
Disjointness and unique factorization justify this identity for each
$n$. Thus Minkowski transfers the uniform $s$th moment, $s\ge1$,
to this child with no cost from the projection. Partial summation
removes $w(n/Y)$ with a constant bounded by its total variation
and supremum. For $Y\ge P^\gamma$ one uses $P^\eta\le
Y^{\eta/\gamma}$, choosing $\eta$ after $\gamma$ and every required
moment tolerance. At smaller states use the usual initial-scale
trivial loss. Grouping the remaining windows consecutively reaches
each prescribed block length with overshoot $O(\eta/\gamma)$ in
relative logarithmic units. The possible gap from the last cofactor
is $O(\eta/\gamma)$ as well. The strict conductor margins and the
finite choice of block cutoffs permit these errors. Fixing any
further subset of labels in the bad-fibre inclusion--exclusion
leaves a child of exactly the same form. This proves the required
heredity on the rational circle, including at nonintegral terminal
orders, for this one choice of positive representation weights.

\subsection{An amplitude cover for thirty seventh powers}

Let $P$ denote the root scale. Throughout this subsection $F$ is the
sum with the nonnegative marked coefficients above, and $f$ is the ordinary sum with a smooth weight dominating those coefficients. On the broad ordinary minor arcs $\mathfrak m_*$
we use
\[
  \int_{\mathfrak m_*}|f|^{56}\ll_\epsilon P^{48+\epsilon}.
\]
For an amplitude $y$ with $0\le y\le1$, write $E_y$ for a
dyadic band $|F|\asymp P^{1-y}$. Fixed factors in the definition
of the band are harmless.

\paragraph{Successive fibre estimates at a fixed amplitude.}
Consider a sequence $(M_i,z_i)_{1\le i\le d}$,
put $L_i=M_i-10^{-6}$, and assume the rational marked-modulus conductor criterion of \cite{field}
holds at each stage with a strict saving above $2z_i$.
For a uniform terminal moment bound
$U_h(Y)\ll Y^{h-7+D}P^\epsilon$, $h\ge7$, define
\[
   C=\prod_{i=1}^d(1-L_i/7),\qquad
   y_{\max}=\min_{1\le i\le d}
       z_i\prod_{j<i}(1-M_j/7).
\]
An empty product is one and an empty sequence permits $y_{\max}=1$.
Then for $0\le y\le y_{\max}$ the marked-fibre argument gives
\[
   |E_y|\ll P^{-7+B(y)+\epsilon},
       \qquad B(y)=(h+2d)y+CD.                         \tag{*}
\]
Here and below $\epsilon$ includes a tolerance on the original scale
that can be chosen arbitrarily small before fixing the windows.

For the truncation detail in (*), integrate the moment of order
$r=h+2d$ on $|F_Y|\ge Y/W$. In the exact decomposition
$F_Y=\sum_m F_m(m^7\alpha)$ we have $\sum_m1/m=O(1)$ and
$Y^{L_1/7}\le m\le Y^{M_1/7}$. Children of size less than
$c(Y/m)/W$ sum to at most $Y/(2W)$ on choosing a sufficiently
small fixed $c$. Weighted H\"older therefore bounds the parent
moment on the good points by a constant times
\[
  \sum_m m^{r-3}\int_{\rm good}|F_Y|^2
      |F_m(m^7\alpha)|^{r-2}
      \mathbf1_{|F_m(m^7\alpha)|\ge c(Y/m)/W}\,d\alpha .
\]
The dyadic sum of $|F_Y|^2$ on each relevant $m^7$-fibre is
$O(Y^2 P^\epsilon)$. Changing variables supplies $m^{-7}$ per
preimage. The child's truncated moment is available at
relative height at most $y/(1-M_1/7)+O(1/\log P)$.
Induction over the remaining steps gives
$O(P^\epsilon Y^{r-7}(Y/m)^{D\prod_{i>1}(1-L_i/7)})$
times $m^{-1}$, as required. On bad points the usual marked
inclusion--exclusion chooses a nonempty partial product $a$
with child size $\gg Y/W$. At scale $Y/a$ its relative height
is at most $(\log W-\log a)/\log(Y/a)+O(1/\log P)\le
\log W/\log Y+O(1/\log P)$. The same-order induction on the
number of remaining marks applies, since its summation costs at
most a constant times $\sum_a a^{7-r}$, which converges at all
used orders. The bottom-scale loss is paid on the original scale
as in the marked shortening argument. The uniform positive conductor
margin allows all fixed factors in these truncations.

\paragraph{Interpolation to one physical split.}
For an integer $t$ between 1 and 30, H\"older on
$E_y\cap\mathfrak m_*$, the ordinary $56$th moment, and (*) give
\[
 \int_{E_y\cap\mathfrak m_*}|f|^t|F|^{30-t}
     \ll P^{23-g_t(y)+\epsilon},\qquad
 g_t(y)=\frac{t}{56}+(30-t)y-
                  \left(1-\frac{t}{56}\right)B(y).
\]
The seventeen closed intervals of the certificate cover $[0,1]$.
Use $t=15$ up to $1923177/50000000=0.03846354$ and $t=1$ on the
remaining sixteen intervals. The first sixteen use the terminal
$h=83/4$ with $\mu(h)=14.2715995$, rounded upwards. The last begins
at $y=0.0516095839$ and uses the full even moment $\mu(24)=17.2932208$.
The 20 conductor pairs satisfy the strict test $\sigma=2z+10^{-10}$
through 62 rational links from the double-completion estimates of
\cite{field}. The gain is affine on each assigned interval.
Substitution at their endpoints gives
\[
 \min_{\rm rows}\min_y g_t(y)/t=
 \frac{5929862850588488729}{21046480000000000000000000}>2.8\cdot10^{-7}.
\]
The file \path{certificates/seventh/old_seed_global.json} supplies all the endpoint
and conductor witnesses. For $|F|\le1$ the mixed $(1,29)$ integral is trivially $O(P)$.

To pass to one fixed representation, put $U=\int|F|^{30}$.
Full-circle orthogonality and the positive ordinary envelope give
$U\le\int |f||F|^{29}$ (replace one marked slot in the counted
solutions). On the ordinary major arcs the ordinary $30$th moment
is $O(P^{23})$, so H\"older bounds the contribution by
$O(P^{23/30}U^{29/30})$. On a minor-arc cell with exponent $t$,
H\"older gives the bound
\[
 \left(\int_{E_y\cap\mathfrak m_*}|f|^t|F|^{30-t}\right)^{1/t}
       U^{1-1/t}.
\]
After division by $P^{23}$, these estimates, with the strict gain
and only $O(\log P)$ dyadic cells, imply $U\ll P^{23}$ by
absorption. Substitution of this bound back into the last display
gives a strict power saving on $\mathfrak m_*$ for the single
physical product $fF^{29}$. The annular pruning uses ordinary
moment order $30>14$ and the sharp marked order $30$. The marked
major-arc lower bound thus applies with one ordinary and twenty-nine
marked roots.

\subsection{Positivity on the major arcs}
Write $P=N^{1/7}$. Choose the root weight positive near $30^{-1/7}$ and its ordinary envelope smooth, nonnegative, supported away from zero and at least as large. Then the real singular integral for the product $fF^{29}$ is positive by the change of variable in one coordinate near the point with all thirty equal. For a fixed modulus $q$, all marked primes exceed $q$ once $P$ is large. Poisson summation on the unrestricted cofactor of each marked root gives the ordinary complete sum at $a/q$ and the same archimedean weight for every tuple of prime factors. Its normalization is multiplied by the sum of the reciprocals of their products, bounded above and below by positive constants. The error tends to zero after normalization on every fixed major-arc core, since all cofactor ranges have positive power length. For the outer part of the broad arcs the ordinary pruning estimate in \cite{field} and $\int|F|^{30}\ll P^{23}$ give, for some $\tau>0$,
\[
 \int_{\mathfrak M_*\setminus\mathfrak M(U)}|fF^{29}|
       \ll U^{-\tau/30}P^{23}.
\]
Here the core consists of $q(1+P^7|\alpha-a/q|)\le U$. Take $U$ large and fixed before letting $P$ tend to infinity.

For completeness, every target has a primitive local solution. For $p\ne7$, the set of seventh powers including zero in $\mathbb F_p$ has at least $1+(p-1)/7$ elements. Cauchy--Davenport covers the field with seven summands. Preassign a further unit root equal to $1$, then lift it by Hensel's lemma. At $p=7$, every class mod $49$ has a signed integer representative of magnitude at most $24$, hence is a sum of at most $24$ copies of $1^7$ or $(-1)^7$. For the zero class use a cancelling pair. A unit coordinate can be varied by $7^j t$, $j\ge1$, to change the next seventh-power digit by $7^{j+1}t$ times a unit. This gives solutions at all higher levels, with a uniform positive local density. Extra coordinates can be set to zero in the initial congruences. At large primes the usual complete-sum estimates at thirty summands give an absolutely summable error from $1$ in the local factors, uniformly in $N$; see the local-to-global argument of \cite{field}. The singular series is thus bounded below uniformly. The main term is $\gg P^{23}$, the pruned annulus can be made smaller than half that amount, and the minor arcs save a fixed power of $P$. The Fourier coefficient of $fF^{29}$ at $N$ is positive for every sufficiently large $N$. Its support consists of sums of thirty positive seventh powers.

\section{Finite-degree bounds}\label{sec:finite}

At fixed degree the proof uses the distribution of local
conductor orders. Write \(\theta_e\) for the sum of
\(\log_Xp\) over marked primes with order \(e\) in \(q\).
Pad with order-zero mass to give total \(\theta=M/k\).
Then \(U=\sum e\theta_e\). A prime of conductor order zero imposes
only a unit mask. Inclusion--exclusion leaves progressions with
steps coprime to the active conductor. On each progression the
leading local jets are changed by an invertible affine substitution.
Using \(X\) as an upper box length in the unnormalized Weyl
and Taylor estimates therefore costs no additional exponent.
The same argument removes inactive translated masks after
differencing. Thus the step exponents for Taylor degree \(D\) are
\(s_e=\lceil e/(D+1)\rceil\), including \(s_0=0\).
The denominator \(R_i\) of coefficient \(D+1-i\) has logarithm
\[
 r_i=\sum_e\theta_e(e-(D+1-i)s_e)_+ .
\]
At a fixed \(U\), a lower convex hull on the \(e\)-axis
gives the worst value of each affine conductor test over
the admissible distributions. The interval union is
checked with rational endpoints. The diagonal term in the
two-coefficient test requires \(D(D+1)\sigma\le1\).

Condition on equality of the first \(i-1\) Taylor coefficients.
There are \(O(1+\delta_i R_i/R_{i-1})\) allowable differences of
coefficient \(i\), with \(R_0=1\) and
\(\delta_i\asymp Y^{-(D+1-i)}\). For one fixed difference,
Cauchy's inequality on coefficient-cell occupancies bounds
the translated correlation by the exact-coincidence
correlation. The windows in the lower coordinates may
increase by fixed factors. The result replaces the factor
\(1+X/Y^D\) in the two-coefficient estimate by \(1+R_1/Y^D\).
The same argument can be iterated. The normalized exact-top
count after \(j\) equalities and one more near-coefficient
has the bound
\[
 X^{-1}+R_{j+1}^{-1}
 +\delta_{j+1}\left(\frac{R_{j+1}}{X R_j^2}+\frac1{R_j}\right).
\]
This is the valuation and Hensel estimate of \cite[Lemma A.8]{Wooley}
with the root difference divisible by \(R_j\). Coloring the initial
residues for the finitely many power maps gives the needed valuation
conditions with bounded multiplicity.

We also use Taylor tests after arithmetic \(A\) steps in
the monomial phase. Their adjacent-order differences are
verified to preserve length gaps and to lose at most the
logarithmic weight of one prime per unit drop in its
conductor order. The average incidental gcd then pays for
the drops. At amplitude \(X^{1-v}\) the marked-moment
bounds have the forms \(E_h+(h-r)v\) and
\((1-L/k)E_h+(h+2-r)v\). The latter is used only where the
conductor test saves more than \(2v\). The verifier checks
a rational cover of all amplitude levels.

\subsection{Fourier completion at fixed degree}

Finite shifts can also enclose a Fourier transformation.
For \(i\) outer differences and \(j\ge1\) dual differences,
separate the primes of conductor order at most \(i+j+1\).
Writing that cutoff as \(e_0\), their total conductor weight
\(b\) satisfies
\[
   0\le b\le\min(U,e_0(M-U)/(k-e_0)).
\]
A sum over their conductor cosets leaves normalized length
\(L=1-b\) and conductor \(U-b\) in units of \(\log X\).
The remaining radical has weight at most \(M/k-b/e_0\).
The inequality follows from the order distribution by
using \(\sum_e(k-e)\theta_e=M-U\). At the surviving primes
the available valuations suffice to put one factor into
each shift and leave two for the terminal quadratic estimate.

When the chosen outer shifts have total exponent \(C_0\),
the first completion sees conductor \(P_1=U-b-C_0\).
Its dual length exponent is \(Y_1=P_1-L\).
If the desired saving before this use of B is \(2^i\sigma\),
choose a dual saving \(\omega_1>2^i\sigma-L+P_1/2\).
A shift at step \(h\) of the next group has exponent at
most \(Y_1-2^h\omega_1\) and at least the surviving radical
weight. An intermediate group with total exponent \(C_1\)
therefore leaves conductor \(P_1-C_1\). Its next dual length
after completion is \(L-C_1\). At the terminal stage use
the quadratic bound with normalized saving at least
\(\min(Q/2,L_*-Q/2)\) at conductor exponent \(Q\) and
length exponent \(L_*\). Compare the total shifts with
the available valuation budget. These conditions are affine
in the chosen shift totals, conductor and dual heights.
The program eliminates the shift totals and tests
the extremes of the interval for \(b\).

To handle all stationary roots at a prime, label the
boundedly many roots within each dual residue class.
Each arithmetic shift contains the radical, so the label
stays fixed during the difference. On a subsequent
stationary branch the derivative at a fixed frequency is
a nonzero power of the original stationary root modulo
\(p\). Thus there are boundedly many stationary residues,
even when the residue weights are arbitrary and bounded.
This gives the square-root bound at every terminal
exponent at least two. An incidental exponent one
contributes a bounded coefficient of period \(p\).
The valuation calculation in the companion file \path{certificates/notes/finite-dual.md} checks that the cumulative cost of
a dropped valuation is at most one power of \(p\).
The divisor average therefore pays for it before taking
the squares and roots.

For some classical witnesses the rational marked primes
come from a single fixed residue class. Take \(p\equiv3
\bmod4\) and \(p\equiv2\bmod\ell\) for each odd prime
\(\ell\) dividing an exponent of a stationary power map
used by the finite list of words. Then the power maps
are injective on each square coset. In exponent one the
complete sum on such a branch becomes an additive
character sum of \(\lambda s^B+\mu s^A\) over that coset.
The two powers are distinct, \(B\ne0\), and \(\lambda\ne0\).
Writing \(s\) as a fixed constant times a square gives the
usual square-root bound for a rational function of bounded
degree. Only one terminal valuation now needs to be
reserved. The inputs to B itself still retain two
nominal powers because each B is followed by an A step.
The prime number theorem in arithmetic progressions gives
the required prime windows for the classical argument.
This refinement is used with the marked family, whose
cofactor still supplies the major-arc residue classes.

\subsection{Removing conductor primes during the outer shifts}

The outer arithmetic differences can remove the low-order primes.
Use \(i\ge1\) outer and \(j\ge1\) inner shifts and reserve one
terminal valuation. Write \(e_0=i+j\) and \(\theta=M/k\).
Keep the primes of highest conductor order among those above \(e_0\),
up to radical weight \(h\le\theta\). Their mean order is at least
\(U/\theta\) when there are enough such primes. Otherwise keep
all of them. The cost of removing the other primes and giving
each survivor \(i\) shift factors is at most
\[
 \max(e_0\theta,\ k\theta-(k-i)h).
\]
Each outer shift needs compulsory weight at most \(\theta\).
If its maximum exponent \(1-2^u\sigma\) exceeds \(\theta\)
for \(u\le i\), distribute the remaining factors over the
unused capacities. The inner shifts and final reserve
determine how much conductor to leave on the survivors.
The total outer shift exponent \(C_0\) gives first Fourier
conductor \(U-C_0\) in length exponent \(1\).

Resolving inactive residue restrictions by inclusion--exclusion
may reduce a summand's length from \(X\) to \(Z\).
The dual weight then has scale \(q/Z\). Cover it by translated
boxes at scale \(q/X\). The additional factor \(O(X/Z)\)
cancels \(Z/X\) from the Poisson prefactor. The divisor average
handles unintended conductor reductions during the shifts.

For the nonic certificate the useful conductor sizes are close
to \(M=3\). At \(M=3\), two outside shifts can use a total
exponent near \(31/20\). At \(U=3\) the dual conductor exponent
is near \(29/20\) and its length exponent is near \(9/20\).
Two inside shifts give the limiting saving \(\sigma=3/40\)
in the original sum. The finite witness uses strict margins
and covers every relevant conductor. The finite certificates give
rational endpoint choices for the added intervals. Affine
interpolation gives the choices inside each interval.

The removal step can also precede two Fourier transformations.
If the intermediate arithmetic group spends exponent \(C_1\),
the second Fourier conductor has exponent \(P_1-C_1\) and
the second dual length has exponent \(L-C_1\).
At each retained prime one reserves a valuation for every
shift and one for the terminal residue estimate. Thus the
following group of shifts guarantees a nominal exponent
at least two on input to either Fourier step.
For incidental exponents one and zero, the one-digit
completion and subsequent residue weight give a loss at
most \((E-e)/2\) at a nominal exponent \(E\) and actual
exponent \(e\). The next group's loss is taken to the
\(2^{-j}\) power after \(j\ge1\) shifts. In this backwards
calculation the cost of decreasing an actual valuation by
one is at most \(1/2+2^{-j}\le1\). The divisor average
pays for every such decrease.

At degree twelve the allocation of four ordinary and
\(58\) marked roots has sharp marked order \(C=62\).
The trace proves
\[
 E_{1131/19}\le \frac{1092619269833}{41800000000000}<1/38.
\]
The ordinary minor-arc saving is at least
\(\frac{2460243389}{14300000000000}\), and the annular order is
\(62\). This gives \(G(12)\le62\) and almost-all order \(31\)
for primitive locally admissible targets.

For \(w=k(k+1)\), the ordinary minor-arc \(w\)th moment gives
a power saving with \(a\) ordinary and \(b\) marked roots if
\[
 \frac a w-\left(1-\frac a w\right)E_{bw/(w-a)}>0 .
\]
An even marked moment of order \(C>b\) is sharp once
\(C-u-(w-C)E_u>0\) for a prior order \(u\) with
\(u(w-1)\le w(C-1)\). Replace one signed factor by the
ordinary envelope, then apply H\"older on the minor arcs
with the orders \(w,u,C\). The displayed restriction makes
all three weights nonnegative. The ordinary \(C\)th
moment handles the broad major arcs.
The ordinary exponent on
the broad major annulus is \(aC/(C-b)>k+2\), as in
\cite{V89,Davidson}. For intermediate degrees the
representations have \(a+b\ge4k\), sufficient for the
primitive local conditions. Applying Bessel's inequality
to the corresponding kernel gives the almost-all order
\(\lceil a/2\rceil+\lceil b/2\rceil\) on locally admissible
targets.

For eighth powers take six ordinary roots and 31 marked roots.
At $w=72$ the interpolated order is $r=372/11$. The rational enclosure gives
\[
 E_r\le\frac{9648863279079}{121000000000000},\qquad
 \frac6{72}-\frac{66}{72}E_r\ge
 \frac{1351136720921}{132000000000000}>0 .
\]
At $u=504/17$ the margin in $38-u-34E_u$ is at least
$918501489/85000000000$. Thus $C=38$ is a sharp marked moment.
The annular order is $228/7>10$, and $37\ge4k$.
The resulting representation has $6+31=37$ summands.
Wooley obtains the same count in \cite[Appendix~C]{Wooley2}.
The independent number-field argument in \cite{field} gives $38$.
For the tested field allocations of 37 roots the largest recorded margin
was about $-0.01909$; this numerical observation leaves the
uniform 37-summand question open.

\subsection{Using full-smooth factors in the final minor-arc estimate}

Let \(S\) be the full upper-smooth sum and \(F\) the marked
sum. At an even full-smooth order \(v\), choose
\(\tau=(k-2E_v^{\rm sm})/v^2>0\). A second even order
\(t>k+1\) and the proof of \cite[Theorem~3.3]{BWminor}
give \(\sup |S|\ll P^{1-\rho+\epsilon}\) outside
\(\mathfrak M(P^{1-\rho/(2\tau)}R)\) when
\[
 0<\rho<\left(t+\frac{1+E_t^{\rm sm}}{2\tau}\right)^{-1},
 \qquad \frac12<1-\frac{\rho}{2\tau}<1.
\]
The smoothness bound \(R\) may be chosen so that these major
arcs lie inside the broad ordinary arcs of \cite{Davidson}.
Both full-smooth excesses come from the even admissible
exponents of \cite{VW00}. The marked \(E_r\) comes
from the finite conductor calculation.

For an allocation of \(a\) full-smooth, \(o\) ordinary and
\(b\) marked roots, put \(w=k(k+1)\) and \(r=bw/(w-o)\).
H\"older's inequality, using the ordinary \(w\)th moment
and the full-smooth pointwise bound, gives the minor-arc
saving
\[
 \frac{o}{w}+a\rho-\left(1-\frac{o}{w}\right)E_r .
\]
For a sharp marked order \(C>b\), the relevant annular
order for the unmarked factors is \((a+o)C/(C-b)\).
When \(k\ge14\), take outer width \(P\) in
\cite[Theorem~1.3]{BWmajor}, using \(t=\lfloor k/2\rfloor\)
there. Thus the annular order must exceed
\(2\lfloor k/2\rfloor+4\). This also suffices for the
ordinary pruning bound. H\"older with the sharp \(C\)th
moment of \(F\) gives a logarithmic saving past the core
of width \(Q=(\log P)^{1/15}\).

On the core, the standard smooth expansion in
\cite[proof of Theorem~6.2]{BWlarge} and the marked
expansion in \cite{Davidson} have the same normalized
complete sums and singular integral. The smooth and
marked leading constants are positive. The error
from the smooth expansion has size
\(O(P^{a+o+b-k}Q^3(\log P)^{-1/4})\).
The usual primitive local condition holds at
\(a+o+b\ge4k\). For the density bound, an even
allocation supplies the squared kernel for Bessel's
inequality on primitive locally admissible targets.

\begin{center}
\begin{tabular}{@{}rrrrrrr@{}}
\toprule
\(k\)&\(a\)&\(o\)&\(b\)&\(C\)&Lower bound for \(10^6\) times the saving&Upper bound\\
\midrule
16 & 4 & 0 & 84 & 90 & 2842 & 88 \\
17 & 4 & 0 & 90 & 96 & 839 & 94 \\
18 & 4 & 0 & 96 & 102 & 1363 & 100 \\
19 & 5 & 0 & 102 & 108 & 3635 & 107 \\
20 & 5 & 0 & 108 & 114 & 3997 & 113 \\
\bottomrule
\end{tabular}
\end{center}

\section{The comparison over number fields}\label{sec:fields}
We use the conventions of
\cite{field}. Write $J_k$ for the additive subgroup of $\mathcal O_K$
generated by integral $k$th powers. The bound $G_K(k)\le s$ means that
every totally positive $\nu\in J_k$ of sufficiently large absolute norm
is a sum of at most $s$ powers $x_i^k$, where the $x_i$ are nonzero,
totally positive algebraic integers and
$|N_{K/\mathbb Q}x_i|\ll_{K,k,s}|N_{K/\mathbb Q}\nu|^{1/k}$.
The norm threshold may depend on $K$.
The primitive local width requires a unit coordinate in every finite
completion. We write $\Gamma_{0,K}(k)$ for the quantity denoted
by $H_K(k)$ in \cite{field}. Its supremum over number fields is finite
for each $k$.
At $k=5,\ldots,10$ the public field bounds of 2 December are
$17,24,31,38,44,50$. The unpublished septic refinement uses
$\mu_K(83/4)\le14.2711519171$ and a fourteen-interval cover with
positive minimum saving for one ordinary and 29 marked roots.
At $k=9$ the public construction takes seven ordinary and 37 marked
roots over $K$, whereas the rational construction takes five ordinary
and 38 marked roots.
\subsection{Analytic orders}
Apply \cite[Theorem~11.2]{field}. Its second alternative gives $G_K(k)\le\max(S,\Gamma_{0,K}(k))$ at the admissible even order $S$ itself. In the terminology of that argument, the integer $b$ counts ordinary variables. The remaining variables use the marked moment at order $r$ and defect $D$. The conditions include $S>2k$, $b/w>(1-b/w)D$ and $S-b\ge r(1-b/w)$ with $w=k(k+1)$. The preliminary branch of the distributed \texttt{anc/number-field/linear/all\_degrees.py} tests precisely these conditions with strict margin. Its orders in increasing degree are
\[
60,\quad66,\quad72,\quad80,\quad86,\quad94,\quad100,\quad106,\quad114,\quad120.
\]
Theorem~5.26 of \cite{field} gives $\Gamma_{0,K}(p)\le p$ for primes $p\ge5$, settling the four prime rows immediately.
\subsection{Numerical ceilings for the composite degrees}
To evaluate Table~\ref{tab:small}, use the uniformizer and weighted Witt estimates in \cite[\S4]{field}. If $p^a\Vert k$, put $m=k/p^a$, $r=a+1$, $H=(\mathbb F_q^\times)^m$, $f_0=[\mathbb F_p(H):\mathbb F_p]$, $t=[\mathbb F_q:\mathbb F_p(H)]$. Let $L$ be the residue cost in $\mathbb F_p(H)$, so $tL\le m$. Tame places cost at most $k+1$. If $f_0\ge r$, Lemma~4.6 of \cite{field} and the unramified estimate give $4k+r$ at that place.

For a vector of thresholds $N_j$ put $L_s=\sum_{j=s}^a\lceil N_j/p^s\rceil$ and $V=(p-1)\sum_{s=1}^ap^{s-1}L_s$. The odd-place bound is $r+tL(L_0+V)$. At two the coefficient reduction modulo two has kernel of length $L_0$ killed by two. Thus the full length is $2L_0$ and its $2^s$-multiple has length at most $L_{s-1}$ for $s\ge1$. The same digit count as in \cite[(4.3)]{field} bounds the cost including the reserved roots by $r+tL(3L_0+2V)$. Entries below use either the constant thresholds of \cite[(4.3)]{field} or the explicit weighted thresholds in the proof of \cite[Theorem~4.4]{field}.
\begin{center}\small\renewcommand{\arraystretch}{1.13}\begin{tabular}{@{}r l l@{}}\toprule
$k$&Dyadic places&Odd wild places\\\midrule
12& $f_0<3$: $tL\le2$, $N=(7,10,10)$, bound 229&$p=3$: 34\\
14& $f_0<2$: $tL\le3$, $N=(5,5)$, bound 110&$p=7$: 26\\
15& tame&$p=3,5$: 42 and 32\\
16& $tL=1$, $N=(5,8,12,16,16)$, bound 320&none\\
18& $f_0<2$: $tL\le2$, $N=(5,5)$, bound 74&$p=3$: $N=(5,9,9)$, bound 85\\
20& $f_0<3$: $tL\le2$, $N=(17,17,17)$, bound 421&$p=5$: 42\\\bottomrule
\end{tabular}\end{center}
For the small dyadic residue images the possibilities follow from $|H|=(q-1)/\gcd(m,q-1)$. At degrees 12, 14, 18 and 20 the exceptional $q$'s are respectively $\{2,4\}$, $\{2,8\}$, $\{2,4\}$ and $\{2,4,16\}$. In these cases $H$ is the full nonzero set of the subfield it spans, so $L=1$. These bounds hold for every ramification index.
\section*{Computational material}
The accompanying source archive contains exact finite witnesses for
the classical columns of Table~\ref{tab:small}, the seventh-power
fractional-moment and amplitude checks, and the rational tail calculation.
The instructions in \path{certificates/README.md} identify the inputs
for each row. For the field orders at $11\le k\le20$ the integer
recurrence is distributed with \cite{field}. The computed inequalities
enter the analytic representation arguments above.

\end{document}